\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\newcommand{\versiondate}{December 22, 2026}
\usepackage[hidelinks,pdfauthor={Dakota Charles Baker}]{hyperref}
\hypersetup{pdftitle={An improved Stewart\textendash Tijdeman bound and order statistics for abc triples},
  pdfsubject={Version 2, \versiondate}}
\input{glyphtounicode}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\BC}{\mathcal B}
\newcommand{\ML}{\mathcal M_{\le}}
\newcommand{\spc}{C_{\mathrm{sp}}}
\title{\bfseries An improved Stewart--Tijdeman bound and\\
  order statistics for \texorpdfstring{\(abc\)}{abc} triples}
\author{Dakota Charles Baker\\\email{dcb@dakotacharlesbaker.com}}
\date{Version~2 (\versiondate)}

\begin{document}
\maketitle

\begin{abstract}
There are infinitely many positive coprime triples \(a+b=c\) for which
\(\log(c/\rad(abc))>6.7859\sqrt{\log c}/\log\log c\).
The construction uses an embedding of absolute distance as squared Hilbert
distance and a product of spherical polynomial kernels. The variational
certificate for the construction has a ceiling below \(6.87\). We also
determine a high order statistic of \(\log(c/\rad(abc))\) to additive \(o(1)\),
evaluate a divisor-truncated first moment, and obtain a Gumbel limit in an
independent-prime model.
\end{abstract}

\section{The lower bound}

Write \(\rad(n)=\prod_{p\mid n}p\), use natural logarithms, and put
\[
 \mathcal T_X=\{(a,b)\in\ZZ_{>0}^2:a<b,\ a+b\le X,\ \gcd(a,b)=1\},
 \qquad E(a,b)=\log\frac{a+b}{\rad(ab(a+b))}.
\]
Let \(M(X)=\max_{\mathcal T_X}E(a,b)\) for \(X\ge3\).
Stewart and Tijdeman proved that the inequality
\(\log(c/\rad(abc))>\kappa\sqrt{\log c}/\log\log c\)
holds for infinitely many positive coprime triples \(a+b=c\) when
\(\kappa<4\) \cite[proof of Theorem~2, last display on p.~256, and p.~257]{ST}.
Their Theorem~2 is stated with \(\sqrt{\log\rad(abc)}/\log\log\rad(abc)\)
in place of \(\sqrt{\log c}/\log\log c\). The form used here is the last
display of their proof. It implies the stated form for every triple with
\(\rad(abc)>e^{e^2}\), since \(\rad(abc)<c\) for these triples and
\(\sqrt x/\log x\) is increasing for \(x>e^2\).
Bright \cite[journal version, p.~370, (1.2) and following text]{Bright} credits van Frankenhuysen \cite{vF} with the improvement to \(\kappa=6.068\).
Bright proved the inequality for \(\kappa=6.563\), with a coefficient
of about \(6.56338\) from the specialization of
\cite[Theorem~3.1 and Corollary~2.4]{Bright}.

\begin{theorem}\label{thm:lower}
There is an explicit constant \(\spc>6.7859\) such that
\[
 \liminf_{X\to\infty}
 \frac{M(X)\log\log X}{\sqrt{\log X}}\ge \spc.
\]
In particular there are infinitely many positive coprime triples \(a+b=c\)
with
\[
 \log\frac c{\rad(abc)}>6.7859\,\frac{\sqrt{\log c}}{\log\log c}.
\]
\end{theorem}

Version~2 writes out in full the remainder estimates for the saddle
expansion~\eqref{eq:saddle}, the proofs of the two joint laws of marks in
Sections~\ref{subsec:moment} and~\ref{subsec:actual}, and one step in the
proof of Lemma~\ref{lem:code}. It states the exponentially small failure
probabilities that the proof of \eqref{eq:typmark} and~\eqref{eq:manysmall}
gives, locates the inequality of Stewart and Tijdeman in their paper,
credits the work of Robert and Tenenbaum on the kernel of an integer, and
adds ancillary files that carry out the numerical checks of
Sections~\ref{subsec:constant} and~\ref{subsec:ceiling}. The statements of
the numbered results are unchanged.

\subsection{The congruence and the Hilbert space}

Let \(p_1,\ldots,p_k\) be the odd primes up to \(y\), and put
\(u(\nu)=\prod_i p_i^{\nu_i}\) for \(\nu\in\ZZ^k\). Reduction modulo
\(2^m\) is defined on these rationals. If \(\nu\ne\nu'\) give the same
residue and \(u(\nu-\nu')=v/w\) in lowest terms, then \(v\ne w\) by
unique factorization. The logarithm of the larger integer is
\begin{equation}\label{eq:height}
 \mathcal H(\nu-\nu')=\frac12\left(
 \sum_i|\nu_i-\nu_i'|\log p_i+
 \left|\sum_i(\nu_i-\nu_i')\log p_i\right|\right).
\end{equation}
Indeed the two log heights are the positive and negative parts of the
weighted exponent difference. Put \(c=\max(v,w)\), \(b=\min(v,w)\) and
\(a=c-b\). Then \(2^m\mid a\), \(\gcd(a,b)=1\), and the odd prime
divisors of \(bc\) lie among the \(p_i\). Thus
\begin{equation}\label{eq:collision}
 \rad(abc)\le 2^{1-m}a\prod_i p_i,\qquad
 E(a,b)\ge (m-1)\log2-\sum_i\log p_i.
\end{equation}
The summands have opposite parity and may be sorted after applying this estimate.

Let \(x\) be an increasing locally absolutely continuous quantile on
\((0,1)\) with finite first moment and \(x'>0\). For \(u\in(0,1)\) set
\(\phi_u(t)=(\one_{u\le t}-t)\sqrt{x'(t)}\) in \(L^2(0,1)\).
If \(U\) is uniform on \((0,1)\), then \(\EE\phi_U=0\),
\begin{equation}\label{eq:feature}
 \|\phi_u-\phi_v\|^2=|x(u)-x(v)|,\qquad
 A:=\EE\|\phi_U\|^2=\int_0^1 t(1-t)x'(t)\,dt.
\end{equation}
The first identity follows by subtracting the indicators and integrating
between \(u\) and \(v\). The second is the Bernoulli variance.
Let \(\lambda_1\ge\lambda_2\ge\cdots\) be the covariance eigenvalues,
with sum \(A\). For a mean-zero orthonormal family \(z_j\), set
\(A_j(t)=\int_0^t z_j(v)\,dv\) and \(W_j=A_j^2/[t(1-t)]\).
The operator \(Tz=\int_0^1 z(u)\phi_u\,du\) maps \(z_j\) to
\(A_j\sqrt{x'}\) and is Hilbert--Schmidt by \eqref{eq:feature}. Its
two covariance products \(TT^*\) and \(T^*T\) have the same nonzero
eigenvalues. By Ky Fan's inequality \cite[Theorem~1, (4), p.~762]{Fan}
with one positive compact operator and the identity unitary, the sum of
its quadratic forms on any orthonormal \(j\)-tuple is at most the sum
of its first \(j\) eigenvalues, in decreasing order with multiplicity.
Multiply these inequalities by \(c_j-c_{j+1}\), for
\(1>c_1\ge\cdots\ge c_d>0\) and \(c_{d+1}=0\), and sum to obtain
\[
 \sum_{j=1}^d c_j\lambda_j
 \ge \int_0^1 \sum_{j=1}^d c_j A_j(t)^2 x'(t)\,dt.
\]
Bessel's inequality on \(\one_{[0,t]}-t\) gives \(\sum_jW_j\le1\).
Choose \(x\) by
\begin{equation}\label{eq:quantile}
 V_0=\sum_jc_jW_j,\qquad x'(t)=\frac1{t(1-t)(1-V_0(t))},
 \qquad x(1/2)=0.
\end{equation}
Since \(V_0\le c_1<1\), \(x\) grows at most logarithmically at the
endpoints. The preceding inequality and change of variables give
\begin{equation}\label{eq:entropy}
 A-\sum_jc_j\lambda_j\le1,\qquad
 \mathfrak h_x:=\int_0^1\log x'(t)\,dt
   =2-\int_0^1\log(1-V_0(t))\,dt.
\end{equation}

\subsection{A product bound for spherical codes}

Bachoc, Ben-Haim and Litsyn give an asymptotic bound for spherical
products with equal block weights and no remainder
\cite[Remark~4.9, second bullet]{BBL}. Barg and Nogin use a truncated
recurrence and its positive eigenvector to obtain the single-sphere
bound \cite[Theorems~2 and~4, and Lemma~4]{BN}. The estimate below
allows unequal covariance weights, asymptotic block norms and a
positive semidefinite remainder in the Gram matrix.

Define
\[
 \rho(c)=\tfrac12\big((1-c^2)^{-1/2}-1\big),\qquad
 \mathcal R(c)=(1+\rho(c))\log(1+\rho(c))-\rho(c)\log\rho(c)
\]
with \(\mathcal R(0)=0\). For \(c=\cos\theta\), \(0<\theta<\pi/2\),
this is the Kabatiansky--Levenshtein upper bound for the asymptotic
rate of spherical codes of minimum angle \(\theta\), expressed in
natural logarithms per ambient dimension
\cite[Russian edition, Theorem~4, (54), p.~20]{KL}.

\begin{lemma}\label{lem:code}
Consider vectors in a sum of \(k\) copies of the Hilbert space, with inner
products divided by \(k\). Suppose their squared norms are \(A+o(1)\)
uniformly, and that their squared norms in the \(d\) separate
dimension-\(k\) covariance blocks are \(\lambda_j+o(1)\). If all distinct
normalized inner products are at most \(\sum_jc_j\lambda_j-\epsilon\)
for fixed \(\epsilon>0\), the cardinality is at most
\(\exp(k\sum_j\mathcal R(c_j)+o(k))\).
\end{lemma}

\begin{proof}
Rescale each selected block to length \(\sqrt{\lambda_j}\) in the
normalized units, taking a block of zero weight to be zero. For positive
weight write \(T_j\) for the Gram matrix of the unit directions. The
modified Gram matrix is exactly
\(\widetilde G=\sum_j\lambda_j T_j+G_{\rm rem}\), with
\(G_{\rm rem}\succeq0\). Cauchy--Schwarz bounds its entrywise difference
from the original matrix by \(o(1)\), uniformly since \(d\) is fixed.
Its off-diagonal entries are at most \(b_0=\sum_jc_j\lambda_j-\epsilon/2\)
for large \(k\), and its diagonal entries are bounded.

Since the bound is asymptotic in \(k\), we may take \(k\ge3\).
Write \(P_i^{(k)}\) for the Gegenbauer polynomial in the convention
of Delsarte, Goethals and Seidel in ambient dimension \(k\).
Put \(h_i=P_i^{(k)}(1)\) and \(Q_i=P_i^{(k)}/h_i\).
For a real orthonormal basis \(Y_1,\ldots,Y_{h_i}\) of the
degree-\(i\) spherical harmonics with respect to uniform probability
measure, the addition formula
\cite[Theorems~3.2 and~3.3, p.~367]{DGS} gives
\[
 Q_i(\langle v,w\rangle)
   =\frac1{h_i}\sum_{\ell=1}^{h_i}Y_\ell(v)Y_\ell(w)
   \qquad(v,w\in S^{k-1}).
\]
Its matrix on any finite family of unit vectors is therefore a
Gram matrix, even when directions repeat. Substituting
\(h_i=(2i+k-2)(i+k-3)!/(i!(k-2)!)\) in the recurrence of
\cite[Definition~2.1 and Theorem~2.4, pp.~364--365]{DGS} gives
\(tQ_0=Q_1\) and, for \(i\ge1\),
\[
 tQ_i(t)=\frac{i+k-2}{2i+k-2}Q_{i+1}(t)
          +\frac{i}{2i+k-2}Q_{i-1}(t).
\]
Truncate the recurrence to degrees \(0,\ldots,r\).
The Perron eigenvector gives a polynomial \(f\) with nonnegative
coefficients in this basis. For its eigenvalue \(\mu\),
\((t-\mu)f\) has only a nonnegative term of degree \(r+1\).
The symmetric representation has adjacent entries
\[
 \sqrt{\frac{(i+1)(i+k-2)}{(2i+k)(2i+k-2)}}.
\]
For \(r=\lfloor k\rho(c)\rfloor\) use a vector that is constant on the
last \(\lfloor\sqrt k\rfloor\) positions and zero elsewhere in the
Rayleigh quotient. The adjacent entries there tend uniformly to
\(\sqrt{\rho(1+\rho)}/(1+2\rho)\). Hence
\(\mu\ge 2\sqrt{\rho(1+\rho)}/(1+2\rho)-o(1)=c-o(1)\).

Use this polynomial in each positive block and set
\(F_{ab}=\prod_j f_j((T_j)_{ab})\).
Both \(F\) and each \(((T_j)_{ab}-\mu_j)f_j((T_j)_{ab})\) are
positive semidefinite as matrices by the addition formula and the
Schur product theorem. Applying the Schur product with the remaining
factors and with \(F\) yields
\[
 (\widetilde G-b_0\one\one^{t})\circ F\circ F
 \succeq \big(\textstyle\sum_j\lambda_j\mu_j-b_0\big)(F\circ F).
\]
The residual kernel contributes a positive semidefinite matrix.
The factor on the right is at least \(\epsilon/4\) for large \(k\).
For \(N\) vectors, summing the entries on the left gives at most
\(O(N)F_{11}^2\) by the off-diagonal signs. Here every diagonal entry
of \(F\) equals \(F_{11}=\prod_jf_j(1)>0\), since \(Q_i(1)=1\) and the
Perron vector of the irreducible truncated recurrence has positive
entries. The sum on the right, before
its coefficient, is \(\operatorname{tr}(F^2)\ge N^2F_{11}^2/\operatorname{rank}F\)
by Cauchy--Schwarz. Each polynomial kernel has rank at most
\(\binom{k+r_j}{r_j}\) by its monomial expansion in one argument, and the
product kernel has rank at most their product. Stirling's formula
now gives the asserted bound.
\end{proof}

\subsection{The explicit constant}\label{subsec:constant}

Use \(z_j(t)=\sqrt{2j+1}P_j(2t-1)\), with \(P_j\) the Legendre
polynomial, in \eqref{eq:quantile}. The \(W_j\) are symmetric
polynomials, so \(x(U)\) has mean zero and exponential tails. Fix
\(\delta>0\), set \(Z_H=H/(1+\delta)\) and
\(\Delta_i=k\log p_i/Z_H\), and round independent coordinates \(x(U_i)\)
to the nearest multiples \(\Delta_i\nu_i\).
For \(y\asymp\sqrt H\), the maximum mesh is \(O(H^{-1/2})\).
Let \(g\) be the density of \(x(U)\). The derivative of
\(\log g(x(t))\) with respect to \(x\) is the derivative of
\(1/x'(t)\) with respect to \(t\), hence bounded.
The information \(-\log g(x(U))\) and the squared feature and block
norms have finite second moments. For the latter, use
\eqref{eq:feature} with a fixed point and the exponential tails.

Chebyshev's inequality for the information, the mean coordinate, and
the total and block squared norms gives simultaneous errors at most
\(k^{-1/10}\) in their empirical averages with probability \(1-o(1)\).
In normalized squared norm the rounding changes the concatenated
feature by at most \(\max_i\Delta_i\), by \eqref{eq:feature}. Thus the
rounded typical cells have empirical mean \(o(1)\), total norm
\(A+o(1)\) and block norms \(\lambda_j+o(1)\) in squared units.
The log density changes across a cell by \(O(\sum_i\Delta_i)=o(k)\).
A cell meeting the typical set therefore has probability at most
\(\exp(-k\mathfrak h_x+o(k))\prod_i\Delta_i\). The resulting set of
integer vectors \(\mathcal V\) satisfies
\begin{equation}\label{eq:typical}
 \log|\mathcal V|\ge k\mathfrak h_x-\sum_i\log\Delta_i-o(k).
\end{equation}

In a residue class with no pair of height \(\le H\), the signed term
in \eqref{eq:height} is \(o(Z_H)\) because each empirical mean is
\(o(1)\). Every distinct pair thus satisfies
\((2k)^{-1}\sum_i|\Delta_i\nu_i-\Delta_i\nu_i'|>1+\delta-o(1)\).
By polarization and \eqref{eq:entropy}, the feature inner products
are at most \(\sum_jc_j\lambda_j-\delta+o(1)\). Lemma~\ref{lem:code}
applies with a fixed margin. There are \(2^{m-1}\) possible unit
residues. Comparing their total capacity with \eqref{eq:typical} forces
a collision of height at most \(H\) for
\[
 m\log2=k\left(\mathfrak h_x-\sum_j\mathcal R(c_j)+\log(Z_H/k)\right)
     -\sum_i\log\log p_i-o(k),
\]
where the sublinear subtraction is chosen to dominate the errors and
the integer rounding.
The prime number theorem with its classical error term
\(\vartheta(y)=y+O(y\exp(-c\sqrt{\log y}))\) and partial summation give
\[
 k\sim y/\log y,\qquad
 k^{-1}\sum_i\log p_i=\log y-1+o(1),\qquad
 k^{-1}\sum_i\log\log p_i=\log\log y+o(1).
\]
We use this form of the prime number theorem
\cite[Chapter~6, Theorem~6.9, (6.13)]{MV} and the estimate
\(\sum_{p\le y}p^{-1}=\log\log y+O(1)\)
\cite[Chapter~2, Theorem~2.7(d)]{MV} below.
Inserting these estimates into \eqref{eq:collision}, with
\[
 \mathcal G=-\int_0^1\log(1-V_0(t))\,dt-\sum_j\mathcal R(c_j),
\]
gives \(E(a,b)\ge k(3+\mathcal G+\log(H/y^2)-\log(1+\delta)+o(1))\).
For \(y=b_0'\sqrt H\), multiplying by \(\log H/\sqrt H\) yields
\(2b_0'(3+\mathcal G-2\log b_0'-\log(1+\delta))+o(1)\).
Take the height limit first, then \(\delta\downarrow0\). The maximum
in \(b_0'>0\) occurs at \(b_0'=e^{(1+\mathcal G)/2}\) and is
\begin{equation}\label{eq:constant}
 \spc=4e^{(1+\mathcal G)/2}.
\end{equation}
Taking \(H=\log X\) proves the liminf inequality with this constant.

For \(c_j=(0.260,0.054,0.021,0.011)_j\), integration of the Legendre
equation gives
\[
 A_j(t)=-\frac{2\sqrt{2j+1}}{j(j+1)}t(1-t)P_j'(2t-1).
\]
In \(r=(2t-1)^2\), the coefficients of \(V_0\) in ascending order are
\[
 \frac{1}{64000}(12627,-8886,-4224,5334,-4851).
\]
Integrating \(r^q\) as \(1/(2q+1)\) gives
\[
 I_5:=\sum_{m=1}^5\frac1m\int_0^1 V_0(t)^m\,dt>0.15427546.
\]
This is a lower bound for the integral of \(-\log(1-V_0)\).
The four upper bounds for \(\mathcal R(c_j)\) are
\[
 0.08969873,\qquad 0.00600699,\qquad 0.00111528,\qquad 0.00034507.
\]
Here are rational checks of the bounds. For the integral, if \(a_i\)
are the five integer coefficients above, evaluate
\[
 I_5=\sum_{m=1}^5\ \sum_{i_1,\ldots,i_m=0}^4
 \frac{a_{i_1}\cdots a_{i_m}}{m\,64000^m(2(i_1+\cdots+i_m)+1)}.
\]
For the rates use \(q_j=(\lfloor 10^{16}/\sqrt{1-c_j^2}\rfloor+1)/10^{16}\)
as an upper bound for \((1-c_j^2)^{-1/2}\), with the floor obtained by
squaring integers. The function of \(\rho\) is increasing, so use
\((q_j-1)/2\) for \(\rho\) in
\(\log(1+\rho)+\rho\log(1+1/\rho)\).
Reduce each log argument by powers of two into \([1,2]\). For such an
argument \(v\), with \(u=(v-1)/(v+1)\), use the upper bound
\[
 2\sum_{\substack{1\le i\le79\\ i\ \mathrm{odd}}}\frac{u^i}{i}
   +\frac{2u^{81}}{81(1-u^2)},
\]
also at \(v=2\) for the terms from range reduction.
With \(v_0=(1+0.15427546-0.09716608)/2\), the resulting lower bound
\(4\sum_{j=0}^{10}v_0^j/j!>6.78591439\) proves \(\spc>6.7859\).
Two scripts in the ancillary files of this paper carry out these
computations and those in the proof of Proposition~\ref{prop:ceiling}.
The function \(\sqrt H/\log H\) is increasing for \(H>e^2\).
For all sufficiently large \(X\) the liminf inequality gives a triple
with \(E>6.7859\sqrt{\log X}/\log\log X\). Its score tends to infinity
along any such choice as \(X\to\infty\), so the heights cannot remain
bounded. Comparing its height with \(X\) gives the strict inequality
at \(c\) for infinitely many triples.

With no selected covariance blocks, \(V_0=0\) and the quantile is
logistic. For a fixed margin the off-diagonal inner products of
any class with no pair of height at most \(H\) are bounded above
by a negative constant. Summation against the all-ones vector,
using positivity of the Gram matrix and bounded diagonal entries,
bounds the class size by a constant. The same count then has
\(\mathcal G=0\), giving the lower-construction coefficient
\(4\sqrt e=6.59488\ldots\).

\subsection{The variational ceiling}\label{subsec:ceiling}

\begin{proposition}\label{prop:ceiling}
For an arbitrary finite mean-zero orthonormal system in
\eqref{eq:quantile}, the coefficient \eqref{eq:constant} satisfies
\(\spc<6.87\). More precisely the gain satisfies
\[
 \mathcal G\le \sum_{j\ge1}\sup_{0\le c<1}
 \left\{\frac{-\log(1-c)}{j(j+1)}-\mathcal R(c)\right\}<0.08.
\]
\end{proposition}

\begin{proof}
Convexity and \(\sum_jW_j\le1\) give
\(-\log(1-\sum_jc_jW_j)\le\sum_jW_j[-\log(1-c_j)]\).
The operator on the mean-zero space with form
\(\int_0^1(\int_0^t z)^2/[t(1-t)]\,dt\) is diagonal on the shifted
Legendre basis. Indeed the Legendre identity for \(A_j\) and integration
by parts give
\(\int A_i A_j/[t(1-t)]\,dt=\one_{i=j}/[j(j+1)]\).
The form is bounded by Bessel's pointwise inequality, and the
Legendre polynomials are complete by polynomial approximation.
Apply the weighted Ky Fan inequality to the decreasing weights
\(-\log(1-c_j)\) and subtract the respective rates.

For the first supremum write \(c=\operatorname{sech}u\).
The stationary equation is \(2u=\sinh u+\tanh u\).
The derivative of \(\sinh u+\tanh u-2u\), with \(v=\cosh u\),
is \((v-1)(v^2-v-1)/v^2\), so there is a unique positive root.
For \(g(c)=-\tfrac12\log(1-c)-\mathcal R(c)\), one has
\(g'(0.45)>0\), \(g'(0.47)<0\) and \(g(0.45)<0.069\) by the
same logarithmic series bounds as above. The derivative formula
below bounds \(|g'|\) by \(0.1\) on \([0.45,0.47]\), by bounding
each positive factor in \(\mathcal R'(c)\) at the ends of the
interval. This bounds the maximum of \(g\) by \(0.071<0.072\).
For \(j\ge2\), put \(\lambda=1/[j(j+1)]\le1/6\).
Differentiation gives
\[
 (1-c)\mathcal R'(c)
 =\frac{c}{1+c}\frac{\operatorname{arctanh}\sqrt{1-c^2}}{\sqrt{1-c^2}}
 >1/6\qquad (0.1\le c<1).
\]
For this inequality, on \([0.1,0.2]\) bound \(c/(1+c)\) below at
\(0.1\) and the other factor below at \(0.2\). On \([0.2,1)\) the
first factor is at least \(1/6\) and the other is greater than one.
Thus only \(0\le c\le0.1\) is needed. On this interval
\(-\log(1-c)\le c/0.9\) and \(\mathcal R(c)\ge1.74c^2\).
For the latter, \(\rho(c)\ge c^2/4\) and
\(\mathcal R(\rho)\ge \rho(1-\log\rho)\) when written as a function of
\(\rho\). Monotonicity and \(c\le0.1\) give
\(\mathcal R(c)\ge (c^2/4)(1-\log(c^2/4))\ge1.74c^2\).
The supremum is at most \(0.178\lambda^2\) by maximizing the resulting
quadratic. Since
\(\sum_{j\ge2}1/[j^2(j+1)^2]=2\zeta(2)-3-1/4<0.040\),
the asserted upper bound follows. Finally \(4\sqrt e\, e^{0.04}<6.87\).
\end{proof}

\section{High ranks and the truncated first moment}

From now on write \(h=\log X\), \(L=\log h\) and \(S=\sqrt{h/L}\).
For \(n\ge1\) put \(Q(n)=n/\rad(n)\), and let \(D(n)\) be the product
of the full prime powers \(p^e\parallel n\) with \(e\ge2\). Empty
products are one. Call \(d\) powerful if each prime in it has exponent
at least two. Define the multiplicative weight
\[
 w(1)=1,\qquad w(p)=0,\qquad w(p^e)=(p-1)p^{e-2}\quad(e\ge2).
\]
The prime-power geometric sum gives \(Q(n)=\sum_{d\mid n}w(d)\).
For \((a,b)\in\mathcal T_X\), with \(c=a+b\), one has
\(E=\log Q(abc)-\log(ab)\). A marked divisor is a powerful divisor
\(d\mid abc\). Its log score and support are
\[
 J(d)=\log Q(d),\qquad B_d=\log\rad d,\qquad \log d=J(d)+B_d.
\]
The three forms are pairwise coprime, so each \(p^e\parallel d\) has
one label indicating which form it divides. The labeled mark
\(\boldsymbol d=(d_1,d_2,d_3)\) consists of the three subproducts with
product \(d\). Its lattice is
\[
 \Lambda_{\boldsymbol d}=\{(a,b)\in\ZZ^2:d_1\mid a,\ d_2\mid b,\ d_3\mid a+b\}.
\]
Each local form maps onto the residue ring at its prime power. The
Chinese remainder theorem therefore gives \(\det\Lambda_{\boldsymbol d}=d\).
Define the witnessed score and the truncated first moment by
\[
 \widehat E(a,b)=
 \max_{\substack{d\mid abc,\ d\ \mathrm{powerful}\\ d\le ab}}(J(d)-\log(ab)),
 \qquad
 \ML(X)=\sum_{(a,b)\in\mathcal T_X}\frac1{ab}
           \sum_{\substack{d\mid abc\\d\le ab}}w(d).
\]
Every powerful divisor in these definitions divides \(D(abc)\), and
\(Q(D(abc))=Q(abc)\).
Thus \(\widehat E\le E\), with equality if \(D(abc)\le ab\).
Also \(\widehat E\le0\), and \(\ML(X)\le\sum_{\mathcal T_X}e^E\).
Write \(N_X(z),\widehat N_X(z)\) for the respective counts with
\(E\ge z,\widehat E\ge z\).

Use the notation
\begin{align}
 \alpha_p&=1-\frac3{p(p+1)},&
 \beta_p&=\frac{3(p-1)}{p(p+1)},\nonumber\\
 Z(s)&=\prod_p\left(\alpha_p+\frac{\beta_p}{p^s-1}\right),&
 \Phi(s)&=\log Z(s),\quad s>0.\label{eq:Z}
\end{align}
For \(t>0\) take \(s=s(t)\) with \(-\Phi'(s)=t\), and write
\begin{equation}\label{eq:B}
 V=\Phi''(s),\quad w_0=W(3/s),\quad \ell=\log\frac1{s w_0},\qquad
 \BC(t)=st+\Phi(s)-\log(2\zeta(2)s^2\sqrt{2\pi V}),
\end{equation}
where \(W(q)\) denotes the positive solution of \(W(q)e^{W(q)}=q\).

\begin{theorem}\label{thm:rank}
Suppose \(t=2h-u\asymp h\), \(0\le u<2h\), and
\begin{equation}\label{eq:slack}
 \frac{su-3\ell}{\log L}\longrightarrow+\infty .
\end{equation}
Uniformly for \(|y|\le CS\) with fixed \(C\), one has
\begin{equation}\label{eq:witness}
 \widehat N_X(-u+y)\sim \exp(u-y+\BC(t)).
\end{equation}
There is an absolute \(C_0\) such that the same asymptotic holds with
\(N_X\) in place of \(\widehat N_X\) whenever
\begin{equation}\label{eq:rankcondition}
 Xh^{C_0}e^{-\max(0,t+y-h)/40}=o\big(\exp(u-y+\BC(t))\big).
\end{equation}
In particular, for every fixed \(z\in\RR\),
\begin{equation}\label{eq:rankcount}
 N_X(-h+\BC(h)+z)\sim Xe^{-z}.
\end{equation}
If \(E_{X,j}\) is the \(j\)-th largest score in \(\mathcal T_X\)
with multiplicity, then \(E_{X,\lfloor X\rfloor}=-h+\BC(h)+o(1)\).
More generally for \(u=h-\kappa S\) and fixed \(0\le\kappa<2\sqrt6/39\),
\[
 E_{X,\lfloor e^u\rfloor}=-u+\BC(2h-u)+o(1).
\]
For \(u=\sqrt h\,L^2\), the witnessed rank \(\lfloor e^u\rfloor\)
has the same centering and the actual rank is at least
\(-u+\BC(2h-u)+o(1)\).
\end{theorem}

\begin{theorem}\label{thm:moment}
At \(t=2h\),
\[
 \ML(X)\sim \exp(\BC(2h)+3\gamma)\,s^2 w_0^3 .
\]
In particular
\begin{equation}\label{eq:momentlog}
 \log\ML(X)=\BC(2h)-L+2\log L+\log(3/8)+3\gamma+o(1),
\end{equation}
where \(\gamma\) is Euler's constant.
\end{theorem}

Theorem~\ref{thm:rank} is proved in Sections~\ref{subsec:rect}
and~\ref{subsec:actual}, and Theorem~\ref{thm:moment} in
Section~\ref{subsec:moment}.

With \(d_L=\log L-\log12\), the centering has the expansion
\begin{equation}\label{eq:Bexp}
 \BC(2h)=4\sqrt3\,S\left[
 1+\frac{1+d_L/2}{L}
 +\frac{3d_L^2/8+d_L+2+2\pi^2/3}{L^2}
 +O\left(\frac{(1+\log L)^3}{L^3}\right)\right].
\end{equation}
Robert, Stewart and Tenenbaum \cite[Conjecture~A]{RST} propose
that for some real \(C_1\), all coprime positive \(a,b\) satisfy
\[
 E(a,b)<4\sqrt{\frac{3\log R}{\log_2 R}}\left(
 1+\frac{\log_3 R}{2\log_2 R}+\frac{C_1}{\log_2 R}\right),
 \qquad R=\rad(abc),
\]
and that the reverse strict inequality with a constant \(C_2\)
in place of \(C_1\) holds for infinitely many such pairs.
Here the iterated logarithms in the conjecture use the convention
of \cite{RST}, with \(x\mapsto\max(1,\log x)\) for the iterations.
The exact centering in \eqref{eq:B}, including its logarithmic
normalization, is used for unit-scale limits.

Robert and Tenenbaum \cite{RT} study the number of integers \(n\le x\)
with \(\rad(n)\le y\) by a double saddle-point method
\cite[Theorem~3.1, \((3{\cdot}12)\), and Theorem~3.2]{RT}, and the sums
\(\sum_{n\le x}1/\rad(n)\) and \(\sum_{n\le x}n/\rad(n)\)
\cite[Theorems~4.3 and~4.4]{RT}. Their approximant is a truncated mean of
\(n/\rad(n)\), evaluated by a one-variable saddle point
\cite[\((2{\cdot}11)\) and Theorem~8.6]{RT}. In part of the range their
count carries an explicit double-exponential factor, written
\(e^{-\Delta}\) there \cite[Theorem~3.2(ii), \((3{\cdot}18)\) and
\((3{\cdot}24)\)]{RT}, which has the shape of a Gumbel distribution
function. These results concern a single integer. The moment \(\ML(X)\)
is a weighted divisor sum over pairs \((a,b)\), whose local factors come
from the joint divisibility of \(a\), \(b\) and \(a+b\), with the cutoff
\(d\le ab\) inside the divisor sum.

\section{The Euler products and local limits}\label{sec:euler}

\subsection{The two laws and their saddle}

In \(\mathbb Z_p^2\) with normalized Haar measure conditioned on
primitivity at \(p\), the event that one specified form has valuation
\(j+1\), \(j\ge1\), has probability
\((1-1/p)^2p^{-j-1}/(1-p^{-2})=(\beta_p/3)p^{-j}\).
The events for different labels at \(p\) are disjoint. Their
complement has mass \(\alpha_p\). Let \(\pi\) denote the independent
law of labeled marks with these probabilities at each prime.
Only finitely many primes are active almost surely, since the sum
of the activation probabilities is finite. The score has
\(\EE_\pi e^{(1-s)J}=Z(s)\).
The other partition function is
\begin{equation}\label{eq:F}
 F(s)=\prod_p(1+\beta_p p^{-s}/(p^s-1)).
\end{equation}
Use \(\PP_s\) for the score law tilted by \(e^{(1-s)J}/Z(s)\),
and the modulus law for the independent weights proportional to the
factors of \(F(s)\): an inactive weight 1 and a weight
\((\beta_p/3)p^{-es}\) for each label at exponent \(e\ge2\).
Under \(\PP_s\) the activation probability is
\[
 q_p=\frac{\beta_p/(p^s-1)}{\alpha_p+\beta_p/(p^s-1)}.
\]
Given activity, \(j=e-1\) is geometric on \(\{1,2,\ldots\}\)
with ratio \(p^{-s}\) in both laws, and the label is uniform. In the
modulus law the random variable used below is \(\log d\).

Write \(w_0=w\) and \(Y=e^w=3/(sw)\). As \(s\downarrow0\),
\begin{equation}\label{eq:saddle}
 \begin{split}
 \Phi(s)&=Y\left(1+w^{-1}+(1+\pi^2/3)w^{-2}+O(w^{-3})\right),\\
 -s\Phi'(s)&=Y(1+O(w^{-2})),\\
 s^2\Phi''(s)&=2Y(1+O(w^{-1})).
 \end{split}
\end{equation}
To see these estimates, put \(x=s\log p\) and
\(z=3/(sp\log p)=3/(px)\), and write \(f_0(z)=\log(1+z)\),
\[
 f_1(z)=\frac z{1+z},\qquad f_2(z)=\frac{2z}{1+z}-\frac{z^2}{(1+z)^2}.
\]
On the summands \(s\partial_s=x\partial_x\) and \(x\partial_xz=-z\).
Hence \(-s\partial_sf_0(z)=f_1(z)\), and \(s^2\partial_s^2f_0(z)=f_2(z)\)
by \(s^2\partial_s^2=(s\partial_s)^2-s\partial_s\). Termwise
differentiation of \(\Phi\) is justified for \(s>0\) by the locally
uniform convergence of the differentiated series. We first compare the
summands of \(\Phi\), \(-s\Phi'\) and \(s^2\Phi''\) with \(f_0(z)\),
\(f_1(z)\) and \(f_2(z)\), respectively. Put \(\psi(x)=x/(e^x-1)\). Then
\[
 \alpha_p+\frac{\beta_p}{p^s-1}
 =\alpha_p+\frac{p-1}{p+1}\,z\,\psi(x)=(1+z)(1+\delta_p),\qquad
 \delta_p=\frac{\alpha_p-1+z\big(\frac{p-1}{p+1}\psi(x)-1\big)}{1+z}.
\]
For \(x\le1\), the quotient \(1+\delta_p\) is a convex combination of
\(\alpha_p\ge1/2\) and \(\frac{p-1}{p+1}\psi(x)\ge\psi(1)/3>0.19\), so it
lies in \([0.19,1]\) and \(|\log(1+\delta_p)|\ll|\delta_p|\). The bounds
\(\alpha_p-1=O(p^{-2})\), \(\frac{p-1}{p+1}-1=O(p^{-1})\) and
\(\psi(x)-1=O(x)\) give
\[
 |\delta_p|\ll p^{-2}+(x+p^{-1})\min(1,z)\qquad(x\le1).
\]
The functions \(x\psi'(x)\) and \(x(x\psi')'(x)\) are also \(O(x)\) for
\(x\le1\). Applying \(x\partial_x\) once and twice to
\(\frac{p-1}{p+1}z\psi(x)\) therefore gives \(-z(1+O(x+p^{-1}))\) and
\(z(1+O(x+p^{-1}))\), while the model \(z\) gives \(-z\) and \(z\).
Since \(x\partial_x\log(\cdot)=(x\partial_x\,\cdot)/(\cdot)\), the
summands of \(-s\Phi'\) and \(s^2\Phi''\) differ from \(f_1(z)\) and
\(f_2(z)\) by at most a constant times the right side of this
bound, and the same holds for \(\Phi\) and \(f_0(z)\).
For \(x>1\) the summand and its two scaled derivatives are
\(O(p^{-2}+(1+x^2)e^{-x}/p)\), because \(1-\alpha_p\le3/p^2\),
\(\beta_p\le3/p\) and \(\alpha_p\ge1/2\). There also
\(0\le f_i(z)\le2z\) with \(z<3/p\).
Summing over \(x\le1\), we have \(\sum_pp^{-2}=O(1)\),
\(\sum_{p\le e^{1/s}}p^{-1}=O(\log(1/s))\),
\(\sum_{p\le Y}x=O(sY)=O(1/w)\) and
\(\sum_{Y<p\le e^{1/s}}xz=\sum_{Y<p\le e^{1/s}}3/p=O(\log(1/s))\).
Over \(x>1\), Chebyshev's bound and partial summation bound
\(\sum_{p>e^{1/s}}p^{-1}g(s\log p)\) by a constant times
\(\int_1^\infty g(r)\,dr/r\), with \(g(r)=(1+r^2)e^{-r}\) and \(g(r)=1/r\).
Since \(\log(1/s)=w+\log w-\log3\), replacing the three sums by
\(\sum_pf_i(z)\), \(i=0,1,2\), costs \(O(w)\) in each case.

By partial summation and the prime number theorem in the form
\(\pi(u)=\operatorname{li}(u)+O(ue^{-c\sqrt{\log u}})\), which follows from
the form of \(\vartheta\) quoted in Section~\ref{subsec:constant}, each
replacement sum may be integrated against \(du/\log u\) with error
\(O(Ye^{-c'\sqrt w})\). Indeed below \(\sqrt Y\) the summands and the
corresponding integrals cost \(O(\sqrt Y\,w)\), since \(f_1,f_2\le2\)
and \(f_0(z)\le\log(1+3/(2s\log2))=O(w)\). Above \(\sqrt Y\) the
functions \(f_i(z(u))\) are decreasing, with
\(|\tfrac{d}{du}f_i(z(u))|\le4\min(1,z)/u\). Partial summation
bounds the error there by a boundary term \(O(\sqrt Y\,w)\) plus a
constant times
\[
 \int_{\sqrt Y}^\infty e^{-c\sqrt{\log u}}\min(1,z)\,du
 \le Ye^{-c\sqrt{w/2}}+\frac3s\int_w^\infty e^{-c\sqrt r}\,\frac{dr}r
 =O\big(Y\sqrt w\,e^{-c\sqrt{w/2}}\big),
\]
using \(u=e^r\) above \(Y\) and \(3/(sw)=Y\).
In the integrals over \(u\ge\sqrt Y\) substitute \(u=Yv\) and put
\(\xi=w^{-1}\log v\), so that \(|\xi|\le1/2\) exactly when
\(e^{-w/2}\le v\le e^{w/2}\). Then \(z=[v(1+\xi)]^{-1}\) and
\(du/\log u=(Y/w)\,dv/(1+\xi)\). The linear term \(c_iz\), with
\(c_0=c_1=1\) and \(c_2=2\), has integral exactly \(c_iY\) over
\(u\ge Y\). Hence the integral of \(f_i(z)\) over \(u\ge\sqrt Y\) is
\(c_iY+(Y/w)\int_{e^{-w/2}}^\infty\Psi_{i,v}(w^{-1}\log v)\,dv\), where
\[
 \Psi_{i,v}(\xi)=\frac1{1+\xi}\left(f_i\Big(\frac{v^{-1}}{1+\xi}\Big)
   -\one_{v\ge1}\frac{c_iv^{-1}}{1+\xi}\right).
\]
Now \(f_i(y)-c_iy\) and its first two derivatives are \(O(y^2)\),
\(O(y)\) and \(O(1)\) for \(0\le y\le2\). For \(v<1\), moreover,
\(f_0(v^{-1}/(1+\xi))\le\log(1+2/v)\), while \(f_1,f_2\le2\) and the
derivatives of \(f_i(v^{-1}/(1+\xi))\) in \(\xi\) are bounded. Hence for
\(|\xi|\le1/2\) and \(k=0,1,2\)
\[
 \big|\partial_\xi^k\Psi_{i,v}(\xi)\big|\ll
 \begin{cases}1+|\log v|,& v<1,\\ v^{-2},& v\ge1,\end{cases}
\]
and \(|\Psi_{i,v}(\xi)|\ll v^{-2}\) for all \(\xi\ge0\) when \(v\ge1\).
Taylor's formula at \(\xi=0\) on \(e^{-w/2}\le v\le e^{w/2}\) has
remainders bounded by \(w^{-2}(\log v)^2(1+|\log v|)\) below one and by
\(w^{-2}(\log v)^2v^{-2}\) above one, up to constant factors, and these
majorants are integrable. Outside this range the Taylor terms are
bounded by \((1+|\log v|)^2\) below \(e^{-w/2}\), and the integrand and
the Taylor terms by \(v^{-2}(1+\log v)\) above \(e^{w/2}\), so they
contribute \(O(w^2e^{-w/2})\). Therefore
\[
 \int_{e^{-w/2}}^\infty\Psi_{i,v}(w^{-1}\log v)\,dv
 =m_i+\frac{m_i'}w+O(w^{-2}),\qquad
 m_i=\int_0^\infty\Psi_{i,v}(0)\,dv,\quad
 m_i'=\int_0^\infty\log v\,\Psi_{i,v}'(0)\,dv,
\]
and the same integral is \(m_i+O(w^{-1})\).

Here \(\Psi_{i,v}(0)=f_i(1/v)-\one_{v\ge1}c_i/v\). The two Mellin
transforms
\[
 \begin{aligned}
 \int_0^\infty v^a\left(\log(1+1/v)-\frac{\one_{v\ge1}}v\right)dv
 &=-\frac{\pi}{(1+a)\sin\pi a}+\frac1a,\\
 \int_0^\infty v^a\left(\frac1{1+v}-\frac{\one_{v\ge1}}v\right)dv
 &=-\frac{\pi}{\sin\pi a}+\frac1a
 \end{aligned}
\]
follow by integration by parts for \(-1<a<0\). Both integrals converge
and are analytic for \(-1<a<1\), so the identities continue to \(a=0\),
where the right sides are \(1-(1+\pi^2/6)a+O(a^2)\) and
\(-(\pi^2/6)a+O(a^3)\). Thus \(m_0=1\) and \(m_1=0\). Since
\(f_2(1/v)=2/(1+v)-1/(1+v)^2\), also
\(m_2=2m_1-\int_0^\infty(1+v)^{-2}\,dv=-1\). Finally
\(yf_0'(y)=f_1(y)\) gives
\(\Psi_{0,v}'(0)=-\Psi_{0,v}(0)-\Psi_{1,v}(0)\), where the two terms
come from the measure factor and from the argument. Differentiating the
two transforms at \(a=0\) gives \(m_0'=(1+\pi^2/6)+\pi^2/6=1+\pi^2/3\).

Adding the replacement errors \(O(w)\), the errors \(O(\sqrt Y\,w)\)
and \(O(Ye^{-c'\sqrt w})\) from the prime number theorem, and the linear
terms, we obtain
\[
 \Phi=Y+\frac Yw\Big(1+\frac{1+\pi^2/3}w+O(w^{-2})\Big),\quad
 -s\Phi'=Y+O\Big(\frac Y{w^2}\Big),\quad
 s^2\Phi''=2Y-\frac Yw+O\Big(\frac Y{w^2}\Big).
\]
In the last expansion \(-Y/w\) is the first transition term of
\(f_2\). This proves \eqref{eq:saddle}.

The mean \(-\Phi'\) is strictly decreasing, since the tilted variance
is positive. It tends to infinity at zero by \eqref{eq:saddle} and
to zero at infinity by domination of the convergent prime sums.
Thus \(s(t)\) exists uniquely. For \(t\asymp h\), \(N=hs\asymp S\),
\(s\asymp(hL)^{-1/2}\), \(w\sim L/2\), and \(s\sqrt V\asymp\sqrt N\).
For the expansion of the stationary exponent use the solution \(s_0\)
of \(s_0t=Y(s_0)\). The relative mean error in \eqref{eq:saddle} is
\(O(w^{-2})\), so the displacement of the saddle is \(O(s_0/w^2)\)
by the variance estimate, and the stationary value changes by
\(O(Y/w^4)\). The equation for \(w\) at \(s_0\) is \(e^{2w}w=3t\).
For \(t=2h\) it gives
\[
 2w=L-d_L+d_L/L+O((1+|d_L|)^2/L^2).
\]
Substitution in
\(2\sqrt{6h/w}\,[1+1/(2w)+(1+\pi^2/3)/(2w^2)+O(w^{-3})]\)
yields \eqref{eq:Bexp}. The logarithmic term in \eqref{eq:B} is \(O(L)\).
The same calculation at \(t=h\) gives
\begin{equation}\label{eq:Bh}
 \BC(h)=2\sqrt6\,S\left[
 1+\frac{1+(\log L-\log6)/2}{L}
 +O\left(\frac{(1+\log L)^2}{L^2}\right)\right].
\end{equation}

\subsection{A local limit estimate}\label{subsec:local}

Delbaen, Kowalski and Nikeghbali give a general Fourier local limit
theorem with moving centers \cite[Theorem~4 and Proposition~1]{DKN}.
Here the estimates use the same reference mean and variance for
both laws, uniformly under the stated radical tilts.

\begin{lemma}\label{lem:local}
For \(t\asymp h\), under \(\PP_s\) the score \(J\) assigns to any
interval \(I\) of fixed length with endpoints \(t+o(\sqrt V)\)
probability \((|I|+o(1))/\sqrt{2\pi V}\). The probability of an arbitrary
unit interval is \(O(V^{-1/2})\). Both conclusions hold for \(\log d\)
under the modulus law, and under either law with an additional
normalized real tilt \(e^{\sum_i z_i s\log\rad d_i}\), \(|z_i|\le1/4\),
with the same reference mean and variance.
\end{lemma}

\begin{proof}
The sum of the centered absolute third moments is \(O(N/s^3)\).
For \(x=s\log p\le1\), the scaled geometric moments are bounded
conditional on activity, and the sum of activation probabilities
is \(O(N)\) by splitting the prime sums at \(Y\).
For \(x>1\) the contribution to the scaled moments is at most a
constant times \(\sum_{x>1}x^3e^{-3x/4}/p=O(1)\), also with the
indicated real tilts. The variance is \(\asymp N/s^2\).
The shift from the original mean is \(O(L/s)\) and the shift from
the original variance is \(O(L/s^2)\). In the range \(x\le1\),
changing the active weights changes the scaled first two moments
by \(O(q_p(x+p^{-2}))\) per prime. The additional unit of exponent
for \(\log d\) costs \(O(q_px)\). The sums are \(O(L)\) by
splitting at \(Y\) and using the reciprocal prime sum up to
\(e^{1/s}\). At \(x>1\) the exponential integrals are bounded.
These shifts are \(o(\sqrt V)\) and \(o(V)\), since \(L/\sqrt N\to0\).
The third-moment bound yields the central Gaussian limit by the
Lyapunov estimate.

For local inversion, the modulus of the characteristic function
of an active geometric contribution at \(p\) is
\[
 \left(1+\frac{2p^{-s}(1-\cos(\theta\log p))}
                    {(1-p^{-s})^2}\right)^{-1/2}.
\]
On the primes in \([h,h^2]\) the total activation probability is
\(\asymp N\) by the prime number theorem. For \(|\theta|\le c/L\),
choose \(c\) so the cosine can be bounded on its central interval.
The triangle inequality with the inactive atom then bounds the
product by
\[
 \exp(-c'N\min(\theta^2/s^2,1)).
\]
For \(c/L\le|\theta|\le c_1\), with fixed sufficiently small \(c_1\),
six fixed primes give the bound \(O((s/|\theta|)^6)\), including
their \(O(s)\) inactive masses. On any remaining fixed compact
frequency range separated from zero, the six resonance sets
intersect pairwise only at zero, by unique factorization of prime
logarithms. Compactness ensures that at least five phases are
bounded away from resonance uniformly. The bound there is
\(O(s^5)\). These last two frequency ranges have total integral
\(o(V^{-1/2})\). The low frequencies are dominated on the
\(1/\sqrt V\) scale by the Gaussian bound, with an exponentially
small remainder for \(|\theta|>s\). All these estimates continue
to hold with the modified laws. Deleting any one prime \(>h^2\)
leaves the concentration estimates intact.

For a fixed width \(\delta>0\), a suitable positive scalar multiple
of \(\operatorname{sinc}^2((x-a-\delta/2)/\delta)\) majorizes
\(\one_{[a,a+\delta]}\), where \(\operatorname{sinc}v=\sin(v)/v\).
Its transform has fixed compact support and supremum \(O(\delta)\).
The absolute integral bounds just proved give
\(\limsup_{h\to\infty}\sqrt V\sup_a\PP([a,a+\delta])\ll\delta\).
For the asymptotic, convolve an interval indicator with a nonnegative
Schwartz approximate identity of compact Fourier support, obtained
by squaring a band-limited Schwartz function and normalizing.
Inversion at fixed smoothing scale gives its integral divided
by \(\sqrt{2\pi V}\), uniformly for the stated displacements.
To remove the smoothing, first choose strips of width \(\delta\)
at the endpoints. Their error in scaled probability is \(O(\delta)\)
by the finer interval bound. Off the strips, sum the errors
over unit intervals using the Schwartz tails and the unit-interval
majorant. This scaled error tends to zero as the smoothing width
tends to zero at fixed \(\delta\). Finally let \(\delta\downarrow0\).
This also covers either convention for the endpoints.
\end{proof}

Undoing the score tilt and applying Lemma~\ref{lem:local}, for
\(T=t+o(\sqrt V)\) we obtain
\begin{equation}\label{eq:tail}
 \PP_\pi(J\ge T)\sim \frac{Z(s)e^{-(1-s)T}}{\sqrt{2\pi V}}.
\end{equation}
Indeed the remaining integral over \(J-T\ge0\) has weight
\(e^{-(1-s)(J-T)}\). Use fixed subdivisions on bounded intervals
and the unit-interval bound on the tails. It contributes
\((1+o(1))/\sqrt{2\pi V}\) since \((1-s)^{-1}\to1\).
For arbitrary \(T\) the right side is an upper bound up to an
absolute factor by summing the unit-interval bounds.
For the modulus law, if \(U=t+o(\sqrt V)\), undoing the tilt gives
\begin{equation}\label{eq:modulus}
 \sum_{\log d\le U}\prod_{p\mid d}\frac{\beta_p}{3}
 \sim \frac{F(s)e^{sU}}{s\sqrt{2\pi V}},
\end{equation}
where the sum is over labeled powerful marks. This time the weight is
\(e^{-s(U-\log d)}\). Sum on unit intervals out to \(M/s=o(\sqrt V)\)
for fixed \(M\), with tail \(O(e^{-M}/(s\sqrt V))\).
The same unit bounds give the corresponding upper bound at arbitrary
\(U\). The residual expectations have the same estimates under the
additional normalized tilts. If
\(H_z=\exp(\sum_i z_i s\log\rad d_i)\) is inserted on the left of
\eqref{eq:tail} or \eqref{eq:modulus}, multiply the corresponding
right side by \(\EE_s H_z\) or \(\EE_{F,s} H_z\), respectively,
where the expectations are under the score and modulus laws.

\subsection{The radical coordinates}\label{subsec:radmarks}

Let \(G_1,G_2,G_3\) be standard Gumbel variables with distribution
\(\exp(-e^{-z})\). Under \(\pi\) conditional on \(J\ge t+v\),
\(v=O(\log L/s)\), the vector
\[
 (J-t-v,\ s\log\rad d_1-\ell,\ s\log\rad d_2-\ell,\ s\log\rad d_3-\ell)
\]
converges jointly to \((Z_0,G_1-\gamma,G_2-\gamma,G_3-\gamma)\),
where \(Z_0\) is exponential of mean one and all four are independent.
For the normalized cutoff sum \eqref{eq:modulus} with \(U=t+v\),
use the scaled deficit \(s(t+v-\log d)\) as the first coordinate.
Its limit is again \(Z_0\), and the last three limits are
\(-\log U_i-\gamma\) for independent gamma variables \(U_i\) of
shape 2 and rate 1, independent of \(Z_0\).

To prove these statements, put \(x_p=s\log p\). The log transform
of the radical coordinates under \(\PP_s\), before centering, is
\[
 \sum_p\log\left(1+\frac{q_p}{3}\sum_i(e^{z_i x_p}-1)\right).
\]
The primes at most \(Y\) cost \(O(sY)=O(1/w)\).
Above \(Y\) linearize the logarithm and replace \(q_p/3\) by
\(1/[p(e^{x_p}-1)]\). For \(x_p\le1\) the log increment is \(O(1/p)\)
and the replacement costs \(O(\sum_{p>Y}1/(s p^2\log p))=O(1/w)\).
At \(x_p>1\) there is exponential decay, and both errors tend to zero.
The estimates are uniform for fixed \(z_i\) near 0 and near \(-1\).
By partial summation with the prime number theorem the contribution
for one coordinate is
\[
 \int_{sw}^\infty\frac{e^{zx}-1}{x(e^x-1)}\,dx
 = z\ell+\log\Gamma(1-z)-\gamma z+o(1).
\]
Subtract \(zx\) in the numerator. Its integral is
\(-z\log(1-e^{-sw})=z\ell+o(1)\).
Expand \((e^x-1)^{-1}\) in exponentials for the remaining integral
to obtain \(\sum_{n\ge1}[-\log(1-z/n)-z/n]\), the Euler product for
\(\log\Gamma(1-z)-\gamma z\).
The law of \(G-\gamma\) has transform \(e^{-\gamma z}\Gamma(1-z)\)
by transforming a rate-one exponential variable by \(-\log\).
For the modulus product the active weights have an additional factor
\(e^{-x_p}\). Replacing the inactive factors \(\alpha_p\) by 1
costs \(o(1)\) in the log product by summable domination and divergence
of the fixed-prime active weight. The limiting centered transform is
\(e^{-\gamma z}\Gamma(2-z)\): the exponential series in the integral
now starts at \(n=2\), with the resulting linear term subtracted
by the same centering. In particular, evaluating the score transform
at \(z_i=-1\) for all three labels gives
\begin{equation}\label{eq:ratio}
 F(s)/Z(s)\sim e^{3\gamma}(s w)^3 .
\end{equation}
Dividing the estimates \eqref{eq:tail} and \eqref{eq:modulus} with
the inserted \(H_z\) by the corresponding estimates without it
transfers these transforms to the respective conditional laws.
Increasing the threshold by a fixed \(r\ge0\), or lowering the
modulus cutoff by \(r/s\), multiplies the limit by \(e^{-r}\)
with unchanged transforms. This proves the stated independence.
It also shows that the conditional score tail has
\(s B_d=3\ell+O_{\PP}(1)\) with uniformly bounded centered
positive exponential moments of some fixed order.

\section{Counting labeled divisors}\label{sec:count}

\subsection{Planar lattices and local conditions}

Kane counts primitive directions in congruence lattices attached to
the repeated-prime parts of the entries
\cite[Lemmas~3--5 and Proposition~7]{Kane}.

In a rectangle contained in \([0,A]\times[0,B]\), use the norm
\(\|(a,b)\|_*=\max(|a|/A,|b|/B)\). For \(\Lambda_{\boldsymbol d}\),
write \(\lambda\) for its first minimum in this norm and
\(\Delta=\log(AB/d)\) for the log ratio of area to determinant.
The number of primitive points is
\begin{equation}\label{eq:rough}
 O(1+AB/d).
\end{equation}
The ordinary discrepancy from area divided by covolume in any
subrectangle, for any sublattice of \(\Lambda_{\boldsymbol d}\), is
\begin{equation}\label{eq:discrep}
 O(1+1/\lambda).
\end{equation}
To see both statements rescale by \(A,B\). In a sublattice take a
shortest Euclidean vector of length \(l\) and complete it to a basis.
Reduce the other basis vector parallel to the first, leaving transverse
spacing \(b_\perp\) with \(b_\perp\ge\sqrt3\,l/2\).
The count on parallel lines incurs a rounding error \(O(1+1/b_\perp)\).
The chord-length function has bounded variation \(O(1)\) by convexity,
so summing the lengths and dividing by \(l\) adds discrepancy \(O(1/l)\).
This proves \eqref{eq:discrep} by norm equivalence. For the original
lattice, if two independent vectors occur in a bounded box, then
\(l,b_\perp=O(1)\), and the count is \(O(1/\det)\) in rescaled units.
If all vectors are on one line, at most two are primitive in the
ambient integer lattice. This proves \eqref{eq:rough}.
The argument also gives the primitive bound for a disk of bounded
radius in a rank-two lattice.

The relative density of primitive points in the marked lattice is
\begin{equation}\label{eq:primdensity}
 \frac1{\zeta(2)}\prod_{p\mid d}\frac p{p+1}.
\end{equation}
At a marked prime choose the marked form and its independent
companion by a unimodular change of coordinates. Divisibility of the
companion by \(p\) is the local failure of primitivity, with
probability \(1/p\). If the marked exponent must be exact, divisibility
of the quotient of the form by \(p\) is a further failure of density
\(1/p\), independently. Thus exactness at a marked prime multiplies
\eqref{eq:primdensity} by \(1-1/p\). At an unmarked prime the relative
factor for forbidding all three square divisibilities among primitive
points is \(\alpha_p\), by the computation in Section~\ref{sec:euler}.

Here is a uniform estimate with these local densities. Suppose
\(d\le AB\le X^2\), \(A,B\le X\), and
\begin{equation}\label{eq:goodshape}
 \lambda\ge e^{-\Delta+B_0},\qquad B_0\ge L^4.
\end{equation}
Use the finite list of marked primes and primes at most \(P=h^{10}\).
The forbidden events at each prime are a union of at most four
sublattices. Their relative densities \(b_p\) are at most \(2/p\)
at a marked prime and \(4/p^2\) at an unmarked prime. They have
sum \(O(1+\log L)\), using Mertens' bound on primes up to \(h^2\)
and the \(O(h)\) bound for the number of prime divisors of \(d\)
above \(h^2\). The total allowed density is \(\gg L^{-2}\):
the marked density costs at most two factors \(1-1/p\) per prime
and the unmarked deficits are summable. The Chinese remainder
theorem multiplies the densities on distinct primes.

Count by the two adjacent Bonferroni truncations at order \(k\asymp L^2\).
Their density difference is at most \((e\sum b_p/k)^k\), and their
expanded intersections use at most \(\exp(O(L^3))\) sublattices.
For each intersection impose primitivity outside the list by
Möbius inversion, omitting the origin. An integer divisor \(n\)
supported outside the list is a unit at all the tested primes.
Thus dilating that intersection by \(n\) gives exactly its points
with coordinates divisible by \(n\). Its density is divided by \(n^2\)
and its discrepancy is \(O(1+1/(n\lambda))\).
There are no nonzero points for \(n>O(1/\lambda)\). The omitted
density tail is \(O(\lambda)\) per intersection, and the summed
counting discrepancy is \(O((1+\log^+(1/\lambda))/\lambda)\).
The elementary shortest-vector area bound gives
\(\lambda\ll e^{-\Delta/2}\) (average a box of area exceeding the
determinant over a fundamental domain and take a difference).
Together with \eqref{eq:goodshape} this gives
\(\Delta\ge2B_0-O(1)\) and \(\lambda\ll e^{-B_0}\).
Also \(\log^+(1/\lambda)\le h\), since a nonzero integer coordinate
has absolute value at least one. Dividing by \(e^\Delta\), the
total error other than the Bonferroni density difference is
\(O(e^{O(L^3)}(1+h)e^{-B_0})\). Both errors are \(o(L^{-K})\)
for each fixed \(K\). This proves the uniform count with the specified
density on boxes of fixed positive proportions. The same absolute
error holds on their subrectangles. Two-variable partial summation
therefore gives the weighted density with \(1/(ab)\) on rectangles
bounded away from the axes in the rescaled units.

One can also exclude the remaining unmarked squares at
\(P<p\le P_1\). Each linear square condition is a sublattice of
relative index \(p^2\), and \eqref{eq:discrep} bounds the union,
after division by \(e^\Delta\), by
\begin{equation}\label{eq:extra}
 O\left(\sum_{p>P}p^{-2}+P_1e^{-B_0}\right).
\end{equation}
In what follows this is used when the expression is \(o(L^{-2})\).

\subsection{The shape after summing over labels}

Fix the uncolored exponents \(p^{e_p}\parallel d\) and assign their
labels \(\sigma(p)\) uniformly and independently. Put \(l_p=e_p\log p\).
For a primitive direction \(v=(v_1,v_2)\), taken up to sign, put
\(v_3=v_1+v_2\), \(v_p(0)=+\infty\), and set
\[
 t_{v,p}=\min(e_p,v_p(v_{\sigma(p)}))\log p,\quad
 G_v=\sum_{p\mid d}(l_p-t_{v,p}),\qquad F_v=\log\|v\|_*+G_v .
\]
The missing powers at each prime give the least positive integer
multiplier \(e^{G_v}\) putting \(v\) in the lattice. Thus \(F_v\) is
the log length of its shortest multiple. At most one form on a
primitive direction is divisible by any prime. For a uniform label
the expected loss \(l_p-t_{v,p}\) is at least \(2l_p/3\).
For distinct directions, each absorbed common prime power divides
their determinant, by the unimodular change for the selected form.
Using \(|\det(v,v')|\le2AB\|v\|_*\|v'\|_*\) gives
\begin{equation}\label{eq:overlap}
 \sum_p\min(l_p-t_{v,p},l_p-t_{v',p})
 \le \log2+\Delta+F_v+F_{v'}.
\end{equation}
Indeed the left side is \(G_v+G_{v'}-\log d+\sum_p\min(t_{v,p},t_{v',p})\).

In the following shape estimates the boxes have
\(\log A=h-o(h)\), \(\log B=h-o(h)\), and \(N=hs\) with \(t\asymp h\).
The constants in these shape estimates may depend on fixed positive
lower and upper bounds for \(t/h\).
Put \(\tau=L^{-5}\). Under either tilted law, the following
conditions hold with probability \(1-O(e^{-c\tau N})\) for a fixed
\(c>0\), for suitable constants:
\begin{equation}\label{eq:typmark}
 \log d\asymp h,\qquad \omega(d)\le CN,\qquad
 \sum_{l_p>C/s} l_p\le \tfrac1{10}\log d .
\end{equation}
For the modulus law we also use, with the same failure bound,
\begin{equation}\label{eq:manysmall}
 \#\{p:\tau/(16s)\le l_p\le\tau/(8s)\}\ge c\tau N .
\end{equation}
For a proof, set \(W_p=sl_p\) on activity and zero otherwise.
The sum of activation probabilities is \(O(N)\).
For \(s\log p\le1\), the conditional average of \(W_pe^{W_p/4}\)
is bounded by geometric summation. For \(x=s\log p>1\),
its unconditional average is \(O(xe^{-x/2}/p)\) in either law.
The sum of the averages is \(O(N)\), by splitting at \(e^w\)
and partial summation. Exponential Markov bounds give
exponentially small upper-tail probabilities for \(CN\) active primes
and \(\sum W_p>C'N\). The primes in \([h,h^2]\) have total
activation probability \(\gg N\), and a positive conditional fraction
have \(W_p\ge1\). This gives the lower bound \(\sum W_p\gg N\)
with exponentially small failure. For the part with \(W_p>C\),
\[
 \log\EE\exp\big(\tfrac18\sum_p W_p\one_{W_p>C}\big)
 \ll Ne^{-C/8},
\]
using \(e^{v/8}-1\le(v/8)e^{v/8}\). Choose \(C\) large after the
lower bound on \(\sum W_p\) is fixed, to obtain \eqref{eq:typmark}.
In \([h,h^2]\), \(s\log p=o(\tau)\), so the number of geometric
indices in \([\tau/16,\tau/8]\) for \(W_p\) is
\(\gg\tau/(s\log p)\), each of probability \(\gg s\log p\).
An exponential Bernoulli bound now gives \eqref{eq:manysmall}
with error \(\exp(-c\tau N)\). The failure probabilities found above
for \eqref{eq:typmark} are \(O(e^{-cN})\), hence also
\(O(e^{-c\tau N})\). The residual weights after undoing
the tilts in \eqref{eq:tail}, \eqref{eq:modulus} are bounded by one,
with normalizing factors of order \(V^{-1/2}\) and \((s\sqrt V)^{-1}\).
Conditioning at the central cutoffs therefore multiplies a failure
probability by at most \(O(\sqrt V)\) or \(O(s\sqrt V)\), and both are
bounded by fixed powers of \(h\). Since \(\tau N\asymp h^{1/2}L^{-11/2}\),
the conditional failure probabilities are still \(O(e^{-c\tau N})\)
after decreasing \(c\), and in particular \(o(L^{-K})\) for every fixed
\(K\). These are conditions on the uncolored powers.

For such a mark, resample a uniformly chosen position from
\(I=\{p:l_p\le C/s\}\) to a uniformly chosen label, allowing the old
label. This transition is symmetric. At \(F_v\le-\Delta/2+o(h)\),
\[
 G_v\le \tfrac12\log d+\tfrac12|\log A-\log B|+o(h).
\]
The sum of expected refreshed losses over \(I\) is at least
\(0.6\log d\), by \eqref{eq:typmark}. Subtracting even the full
current loss leaves \(\gg h\). Division by \(|I|\le CN\) gives
expected increase at least \(c/s\), and the absolute increment
is at most \(C/s\).

For the sublevel set \(\mathcal A(z)=\{\sigma:F_v\le z\}\) sum this
drift over the set. Symmetry cancels internal transitions.
Positive exits land in a strip of width \(C/s\), and each target
has incoming transition mass at most one. Therefore
\[
 |\mathcal A(z+C/s)|\ge(1+c')|\mathcal A(z)|
\]
as long as the sublevel is within the drift range. The argument also
applies to the sublevel intersected with \(G_v\ge g_0\), since exits
through its lower boundary have negative increments. Two independent
lattice vectors of rescaled lengths below \(e^{-\Delta/2}/2\)
would have determinant smaller than \(e^{-\Delta}\).
Consequently there is at most one direction with
\(F_v<-\Delta/2-\log2\). Iterating the sublevel growth from
\(-\Delta/2-D_0\) up to this uniqueness range, with
\(D_0\gg1/s\), and summing disjoint final sets of directions gives
\begin{equation}\label{eq:drift}
 \PP_\sigma(\log\lambda\le-\Delta/2-D_0)\ll e^{-c sD_0}.
\end{equation}
Only finitely many directions occur at any bounded threshold, since
\(G_v\ge0\).

\begin{lemma}\label{lem:smallslack}
In these near-balanced boxes, if \eqref{eq:typmark} and \eqref{eq:manysmall}
hold, \(s\Delta\ge\tau\) and \(\Delta\ge0\), then
\(\PP_\sigma(\log\lambda<-\Delta+L^4)=o(L^{-K})\) for every fixed \(K\).
\end{lemma}

\begin{proof}
Let \(z_0=-\Delta+L^4\) and \(\epsilon=N^{-1/5}\).
For directions with \(G_v\ge\epsilon h\), enlarge the sublevel to
\(z_1=z_0+\theta h\), \(\theta=\epsilon^2/100\), retaining the
lower loss threshold. Since \(\Delta\ge\tau/s\gg L^4\),
the sublevel growth applies throughout, giving a factor
\(\exp(c\theta N)\). At a final coloring represent the losses of
each direction as indicators of initial intervals in the disjoint
union of intervals of lengths \(l_p\). Each has integral at least
\(\epsilon h\), squared norm at most \(\log d\), and by
\eqref{eq:overlap} inner product with any other at most
\(2\theta h+O(1)\). For \(m\) such directions Cauchy--Schwarz gives
\[
 \frac{m^2\epsilon^2 h^2}{\log d}
 \le m\log d+m^2(2\theta h+O(1)).
\]
Here \(\log d\le (2+o(1))h\) by the box sizes and \(\Delta\ge0\).
Absorb the last quadratic term to obtain \(m=O(\epsilon^{-2})\).
Summing over directions and dividing by the growth factor bounds this
exceptional case by \(O(\epsilon^{-2}e^{-c\epsilon^2N})\).

For \(G_v<\epsilon h\) use the \(m_I\ge c\tau N\) positions of
\eqref{eq:manysmall}. The preferred label is the one whose form
is divisible by \(p\) on \(v\), including partial absorption.
A position with no preferred label, or with the wrong label,
loses at least \(\tau/(16s)\). At most
\(m_0=16\epsilon N/\tau\) positions fail this test.
Switch any other position to its cyclic successor. The resulting
\(F_v\) is at most \(-\Delta+L^4+\tau/(8s)<-\Delta/2-\log2\).
The output therefore determines the direction uniquely, and
the switched position is one of at most \(m_0+1\) failed positions
at the output. Each such position determines the reverse switch.
Double counting gives a fraction at most
\((m_0+1)/(m_I-m_0)\ll\epsilon/\tau^2+1/(\tau N)\).
Both exceptional bounds are negligible to every fixed power of \(L^{-1}\).
\end{proof}

\subsection{Summation in logarithmic rectangles}\label{subsec:rect}

Take rectangles \(Ae^{-\eta}<a\le A,\ Be^{-\eta}<b\le B\) for fixed
mesh \(\eta>0\). Put \(r_1=h-\log A,\ r_2=h-\log B,\ R'=r_1+r_2\)
and \(T=t+y-R'\). For \eqref{eq:witness}, the score threshold on
a witness lies in \([T-2\eta,T]\). At first keep
\begin{equation}\label{eq:central}
 R'\le C_1\log L/s
\end{equation}
with \(C_1>4\) fixed. The boxes are near-balanced and the two
thresholds are \(t+o(\sqrt V)\).
The exact probability of a labeled mark under \(\pi\) is
\begin{equation}\label{eq:markpi}
 \pi(\boldsymbol d)=d^{-1}
       \prod_{p\mid d}\frac{p-1}{p+1}\prod_{p\nmid d}\alpha_p.
\end{equation}
For \(d\le X^2\), \(d\pi(\boldsymbol d)\gg L^{-2}\) by the
support estimate above. Thus by \eqref{eq:rough} a mark with
\(d\le AB\) costs at most \(O(AB L^2\pi(\boldsymbol d))\) pairs.

Let \(A_0=su-3\ell\), which tends to infinity faster than \(\log L\).
On the score tail,
\[
 s\Delta=A_0-sy-s(J-T)-(s B_d-3\ell).
\]
By \eqref{eq:tail} and its global bound the overshoot above either
threshold has tail \(O(e^{-(1-s)r})\) at excess \(r\ge0\).
Section~\ref{subsec:radmarks} gives a bounded centered positive
exponential moment for \(sB_d-3\ell\). Since \(sy=O(1/L)\), the
condition \(s\Delta\ge A_0/2\) fails on relative mass \(O(e^{-cA_0})\).
By \eqref{eq:typmark} and \eqref{eq:drift}, the analogous exceptional
mass for \eqref{eq:goodshape} with \(B_0=A_0/(16s)\) is \(o(L^{-K})\)
for each fixed \(K\). Indeed \(-\Delta+B_0\) is below
\(-\Delta/2\) by at least \(3A_0/(16s)\).

For an upper bound count a qualifying pair using its largest
qualifying divisor. Bad selected marks cost a negligible amount by
the crude bound at \(T-2\eta\). For good ones \(ab/d\ge
\exp(A_0/(2s)-2\eta)>P^2\).
If a marked exponent at \(p\le P\) were smaller than its full value,
or an unmarked square occurred at such a prime, multiplying by
\(p\) or \(p^2\), respectively, would preserve the cutoff and increase
the score. Thus the small-prime tests are exact. Omitting exactness
at marked \(p>P\) gives a relative factor \(1+O(h/P)\), since the
support has \(O(h)\) primes. The omitted inactive factors cost
\(1+O(\sum_{p>P}p^{-2})\). The good-shape count is therefore bounded
above per mark by \((1+o(1))\,\operatorname{area}\,\pi(\boldsymbol d)/\zeta(2)\).

For a lower bound use \(T\) and require the support to lie below
\(P_1=\exp(\sqrt{A_0}/s)\). This loses \(o(1)\) of the Euler tail.
For a proof condition on the tilted state of any one prime \(p>P_1\).
After its fixed score contribution is removed from the threshold,
the uniform concentration bound with that prime deleted shows that
the remaining residual tail weight is \(O(1/\sqrt V)\).
Divide by the central tail weight and sum over the active states:
the relative loss is \(O(\sum_{p>P_1}q_p)=o(1)\) by the
integral \(\int_{\sqrt{A_0}}^\infty e^{-x}\,dx/x\).
On the good set \(d\le ABe^{-2\eta}\). Impose the exact local
conditions through \(P_1\) with \eqref{eq:extra}, since
\(P_1e^{-B_0}=o(L^{-K})\) for each fixed \(K\).
Distinct marks then give disjoint sets of pairs. Extra squares
beyond \(P_1\) are allowed and the mark is still a witness.
The count per good mark is asymptotic to
\(\operatorname{area}\,\pi(\boldsymbol d)/\zeta(2)\).

At fixed \(\eta\), the ratio of the two Euler tails is
\(e^{2(1-s)\eta}(1+o(1))\). Multiplying by the box area
\(e^{2h-R'}(1-e^{-\eta})^2\) and using \(e^{sy}=1+o(1)\) gives,
up to factors \(e^{O(\eta)}(1+o(1))\), the count
\[
 \eta^2\frac{\exp(u-y+st+\Phi(s))}{\zeta(2)\sqrt{2\pi V}}\,
 e^{-sR'} .
\]
Outside \eqref{eq:central}, use unit mesh, the crude primitive
count and the arbitrary-threshold bound \eqref{eq:tail}.
Summing \(O(L^2)\) times the same exponential majorant beyond
\eqref{eq:central} costs a relative
\(O(L^2(1+C_1\log L)L^{-C_1})=o(1)\).

The sum over the logarithmic rectangles tends to the integral
\begin{equation}\label{eq:logintegral}
 \iint_{\substack{r_1\ge r_2\ge0\\e^{-r_1}+e^{-r_2}\le1}}
 e^{-s(r_1+r_2)}\,dr_1\,dr_2\sim \frac1{2s^2}.
\end{equation}
Sorting halves the quadrant integral. The additive exclusion has
finite area \(\int_0^\infty-\log(1-e^{-r})\,dr=\zeta(2)\) by the
positive power series. For fixed mesh \(\eta\), shifting both axes
by \(\eta\) and accounting for the two axis strips bounds its mesh
thickening by \(O_\eta(1+s^{-1})\) in weighted area. The diagonal
strip has the same order. Thus boundary cells can be counted fully
above and discarded below. In the interior the cell weights differ
from their integrals by factors \(e^{O(s\eta)}\).
Let \(h\to\infty\) before \(\eta\downarrow0\). This proves
\eqref{eq:witness}. With \(u=\sqrt h\,L^2\), one has
\(su\asymp L^{3/2}\gg\ell\). Taking \(y=\BC(t)\pm\epsilon\) for
fixed \(\epsilon>0\) brackets the witnessed rank, and \(\widehat E\le E\)
gives the stated lower bound for the actual rank. The stationary
exponent has derivative \(s\) in \(t\). Replacing \(2h\) by
\(2h-\sqrt h L^2\) changes it by \(O(L^{3/2})\), below every fixed
inverse-\(L\) order of its leading scale.

\subsection{The moment and its limiting coordinates}\label{subsec:moment}

For the moment, each mark is counted with its incidence weight.
Multiplying \eqref{eq:primdensity} by \(w(d)/d\) gives the local
coefficient \(w(p^e)p^{-e}p/(p+1)=(p-1)/(p(p+1))=\beta_p/3\).
Its Dirichlet series with cutoff on \(\log d\) is exactly \(F\)
in \eqref{eq:F}. Set \(t=2h\) and \(U=2h-R'=\log(AB)\).
The two cutoffs \(U,U-2\eta\) bracket the allowed divisors and
give asymptotically equal series sums by \eqref{eq:modulus}.
For \(0\le s\Delta\le\tau\), the tilted unit-interval bound gives
residual weight \(O((1+\tau/s)/\sqrt V)\). Relative to the full
residual weight, this is \(O(\tau+s)\).
The crude arithmetic count \eqref{eq:rough}, with the weight
\(1/(ab)\), costs at most \(O_\eta(L^2)\) relative to the Euler
coefficient, by the reciprocal primitive product.
Thus this near-cutoff range is negligible.
For the other marks, the failures of \eqref{eq:typmark},
\eqref{eq:manysmall}, and Lemma~\ref{lem:smallslack} are negligible
even with this loss. Both the cutoff and coefficient are independent
of the label assignments. The remaining marks satisfy the uniform
weighted count of \eqref{eq:goodshape}.

The integral of \(1/(ab)\) over a full rectangle is \(\eta^2\).
Thus each full interior central rectangle contributes
\((1+o(1))\eta^2 F(s)e^{sU}/(\zeta(2)s\sqrt{2\pi V})\).
Bound each boundary contribution between zero and the full-box
estimate, using the boundary estimate for \eqref{eq:logintegral}.
Outside \eqref{eq:central} the global bound from \eqref{eq:modulus}
and the same crude \(L^2\) loss give a negligible exponential sum.
Using \eqref{eq:logintegral} and then \eqref{eq:ratio}, we conclude
\[
 \ML(X)\sim\frac{F(s)e^{2hs}}{2\zeta(2)s^3\sqrt{2\pi V}}
 =e^{\BC(2h)}\frac{F(s)}{sZ(s)}
 \sim e^{\BC(2h)+3\gamma}s^2w^3 .
\]
At \(t=2h\), \(s\sim\sqrt{3/(hL)}\) and \(w\sim L/2\) by
\eqref{eq:saddle}, giving \eqref{eq:momentlog}.

There is also a joint limit in the marked population of
\(\ML(X)\), with probability proportional to \(w(d)/(ab)\).
The coordinates
\[
 (s\log(X/a),s\log(X/b),s\log(ab/d),
          (s\log\rad d_i-\ell)_{i=1}^3)
\]
converge to
\[
 (\max(Z_1,Z_2),\min(Z_1,Z_2),Z_3,
          (-\log U_i-\gamma)_{i=1}^3),
\]
where the \(Z_i\) are rate-one exponentials and the \(U_i\) are
shape-2 rate-one gamma variables, all independent before sorting.
For the proof take first a bounded Lipschitz test \(\phi\) of the six
coordinates with compact support. Replace the heights by
\(sr_1,sr_2\) and the deficit by \(s(U-\log d)\). Each coordinate
changes by at most \(2s\eta\), so the expectation of \(\phi\) changes by
\(O(s\eta)\). The parts discarded in the proof of the asymptotic for
\(\ML(X)\) are the rectangles outside \eqref{eq:central}, the marks with
\(0\le s\Delta\le\tau\), the marks failing \eqref{eq:typmark},
\eqref{eq:manysmall} or Lemma~\ref{lem:smallslack}, and the band
\(U-2\eta<\log d\le U\), whose series weight is negligible since the two
cutoffs give asymptotically equal sums. These parts carry
\(o(\ML(X))\) of the weighted count, and in each central rectangle the
discarded marks carry a proportion \(o(1)\) of the series weight, uniformly in the rectangle. They
change the expectation of \(\phi\) by \(o(1)\). For each remaining labeled mark in a full interior central
rectangle the weighted count of its pairs is
\((1+o(1))\eta^2\zeta(2)^{-1}\prod_{p\mid d}\beta_p/3\), uniformly in
the mark. Up to \(o(1)\) times the mass of the rectangle, its
contribution is therefore
\[
 \frac{\eta^2}{\zeta(2)}\sum_{\log d\le U}
 \phi\big(sr_1,sr_2,s(U-\log d),(s\log\rad d_i-\ell)_{i=1}^3\big)
 \prod_{p\mid d}\frac{\beta_p}3,
\]
summed over labeled powerful marks.

Here \(U=t+v\) with \(t=2h\) and \(v=-R'\), and \(|v|\le C_1\log L/s\)
by \eqref{eq:central}. The modulus-law limit of
Section~\ref{subsec:radmarks} holds along every sequence of such \(v\),
hence uniformly in the central rectangles. On the support of \(\phi\)
the pair \((sr_1,sr_2)\) lies in a fixed compact set, and \(\phi\) is
uniformly continuous, so a finite net of values of \((sr_1,sr_2)\)
shows the following. The displayed sum, divided by
\(\eta^2\zeta(2)^{-1}\sum_{\log d\le U}\prod_{p\mid d}\beta_p/3\), equals
\(\bar\phi(sr_1,sr_2)+o(1)\) uniformly in the central rectangles, where
\[
 \bar\phi(x_1,x_2)=\EE\,\phi\big(x_1,x_2,Z_3,(-\log U_i-\gamma)_{i=1}^3\big)
\]
with \(Z_3\) and the \(U_i\) independent as above. By
\eqref{eq:modulus} the mass of a central rectangle is
\((1+o(1))\eta^2F(s)e^{2hs}e^{-sR'}/(\zeta(2)s\sqrt{2\pi V})\). Divided
by the total, these masses are \((2+o(1))s^2\eta^2e^{-sR'}\) by
\eqref{eq:logintegral}. In the scaled variables \(x_i=sr_i\) the
rectangles have side \(s\eta\to0\), and the boundary cells and the
excluded curved region carry vanishing weight, as in the proof of
\eqref{eq:logintegral}. The Riemann sums of the continuous compactly
supported function \(\bar\phi\) therefore converge to
\[
 \iint_{x_1\ge x_2\ge0}\bar\phi(x_1,x_2)\,2e^{-x_1-x_2}\,dx_1\,dx_2 .
\]
This is the expectation of \(\phi\) at the stated limit, since the
sorted pair \((\max(Z_1,Z_2),\min(Z_1,Z_2))\) has density
\(2e^{-x_1-x_2}\) on \(x_1\ge x_2\ge0\).

It remains to show tightness. The normalized mass with \(sr_1>K\) is
at most \((2+o(1))e^{-K}\) by the height integral. The series weight
with \(s(U-\log d)>K\) is \((1+o(1))e^{-K}\) of the total by
\eqref{eq:modulus}, since \(K/s=o(\sqrt V)\) for fixed \(K\). The
radical coordinates have uniformly bounded exponential moments of a
small fixed order of either sign, since the conditional transforms of
Section~\ref{subsec:radmarks} converge at \(z_i\) near zero. With
\(sr_2\le sr_1\) and the deficit, this gives tightness, so the
convergence extends from compactly supported Lipschitz tests to all
bounded continuous tests.

\section{Removing the divisor cutoff from the rank law}\label{sec:leak}

\begin{proposition}\label{prop:leak}
There is an absolute \(C_0\) such that, uniformly for \(0\le v\le h\),
\[
 \#\{(a,b)\in\mathcal T_X:D(abc)>ab,\ E(a,b)\ge-h+v\}
 \ll Xh^{C_0}e^{-v/40}.
\]
With the score condition omitted the bound is \(O(Xh^{C_0})\).
\end{proposition}

Kane splits the count by the product of the square roots of the
largest square divisors and counts solutions on diagonal conics
\cite[Proposition~10 and proof of Theorem~2 in the preprint]{Kane}.
Bernert, Browning, Lichtman and
Ter\"av\"ainen give Fourier bounds for counts with a fixed radical
exponent \cite[Theorem~1.2 and Section~3]{BBLT}. The estimate here
for \(D(abc)>ab\) has a logarithmic loss and an explicit saving
in the score threshold.

In this section \(\tau(n)\) denotes the divisor function. Powers of
\(h\) may have different absolute exponents. We use the elementary
estimate \(\sum_{n\le T}\tau(n)^C\ll_C T(1+\log T)^{O_C(1)}\):
divide by \(n\) and multiply by \(T\), then bound the reciprocal
sum by the Euler product through \(T\) with local factors
\(1+2^C/p+O_C(p^{-2})\). Partial summation gives the version with
\(n^{-1/2}\). In all box applications below the scales are between 1
and \(X^{O(1)}\).

\subsection{Diagonal conics}

For nonzero integers \(z_i\) with \(\gcd(z_1,z_2,z_3)=1\), put
\(D_z=|z_1z_2z_3|\) and \(D_{z,0}=\gcd(z_1z_2,z_2z_3,z_3z_1)\),
with positive gcd. The number of nonzero primitive solutions of
\(\sum_i z_i x_i^2=0\) with \(|x_i|\sqrt{|z_i|}\le H_0\) is
\begin{equation}\label{eq:conic}
 O\left(\tau(D_z)^C\left(1+\frac{H_0\sqrt{D_{z,0}}}{\sqrt{D_z}}\right)\right).
\end{equation}
For a related conic estimate see Heath-Brown
\cite[Corollary~2, p.~556]{HB}. When \(B_i=H_0/\sqrt{|z_i|}\ge1\)
for each \(i\), \eqref{eq:conic} also follows from Browning and
Heath-Brown \cite[arXiv version, Corollary~2, p.~4]{BHB}, with
\(\Delta=D_z\), \(\Delta_0=D_{z,0}\) and \(V=H_0^3/\sqrt{D_z}\).
We give a direct proof using the diagonal coefficients, local
lattices and a determinant estimate on short real arcs.

At a prime reorder the coefficient valuations as \(a'\ge b'\ge0,0\).
First write \(x_3=p^{\lceil b'/2\rceil}w'\). Dividing by \(p^{b'}\)
and reducing modulo \(p^m\), \(m=a'-b'\), gives
\[
 u x_2^2+v' p^{b'\bmod2}(w')^2\equiv0\pmod{p^m},
 \qquad p\nmid uv'.
\]
If \(m=0\) there is no further condition. If \(b'\) is odd the
two valuations have different parity, so both reach \(m\).
The required divisibilities in \(x_2,w'\) have index \(p^m\).
If \(b'\) is even, either both coordinates are divisible by
\(p^{\lceil m/2\rceil}\), or they have common valuation \(j<m/2\).
After division by \(p^j\), impose their ratio modulo \(p^{m-2j}\).
There are at most two unit square roots for an odd prime by simple
lifting, and at most four at \(2\). In the latter case the quotient
of two roots squares to one, and factoring its square minus one
gives the four-root bound since one of the adjacent even factors
has valuation one for modulus at least \(8\).
Each resulting linear lattice has index at least \(p^m\) in the
substituted variables. Restoring \(x_3\) gives local index at least
\(p^{a'-\lfloor b'/2\rfloor}\ge p^{a'-b'/2}\).
Combining the \(O(a'+1)\) local choices by the Chinese remainder
theorem yields at most \(\tau(D_z)^C\) lattices of index at least
\(D_z/D_{z,0}^{3/2}\).

There are no nonzero solutions in the definite case.
Otherwise the scaled real coordinates, after a permutation and
choice of an overall sign of the equation, have the form
\(\varrho(\cos\theta,\sin\theta,1)\) with \(|\varrho|\le H_0\).
For three points on an angular arc of length \(\delta\), factor
out the radial factors and subtract the first row from the
other two. Their first-order parts are parallel and their
remainders are \(O(\delta^2)\). Thus the determinant is
\(O(H_0^3\delta^3)\). In one covering lattice a nonzero
scaled determinant is at least \((D_z/D_{z,0})^{3/2}\).
For \(H_0>0\), take arcs of length a sufficiently small constant
times \(\min(1,\sqrt{D_z/D_{z,0}}/H_0)\). Every three vectors on
such an arc are dependent. A projective line meets the nonsingular
conic in at most two points, each with at most two primitive
representatives. This proves \eqref{eq:conic}. At \(H_0=0\) there is
an empty count.

A second count, used for the Fourier estimate, is
\begin{equation}\label{eq:quad}
 \#\{(x_i,k_i):1\le x_i\le A,\ 0<|k_i|\le B,\ \textstyle\sum_i k_i x_i^2=0\}
 \ll h^C AB^2 .
\end{equation}
First take both vectors primitive. If \(A\le B\), the lattice
perpendicular to the primitive integer normal \((x_i^2)_i\)
has covolume its Euclidean length: complete a plane lattice basis
by an integer vector with pairing one. With \(r=\max x_i\), the
planar primitive count is \(O(1+B^2/r^2)\). Summing on shells of
size \(O(r^2)\) gives \(O(A^3+AB^2)=O(AB^2)\).
If \(A>B\), sum \eqref{eq:conic} with \(H_0=A\sqrt B\).
The constant terms cost \(O(h^CB^3)\).
For the other terms let \(d_{ij}=\gcd(|k_i|,|k_j|)\) and
\(D'=\prod_{i<j}d_{ij}=D_{k,0}\). The three gcds are pairwise
coprime and \(|k_i|=d_{ij}d_{ik}u_i\).
The quotient in the summand after removing \(H_0\) is
\((D'\prod u_i)^{-1/2}\). The three \(u_i\)-sums up to
\(B/(d_{ij}d_{ik})\), with their divisor weights, give
\(O(h^C B^{3/2}/D')\) before the factor \((D')^{-1/2}\).
The resulting factors \(d_{ij}^{-3/2}\) are summable even with
the separated divisor weights. Removing the two primitivity
conditions amounts to summing with \(A/g,B/l\), at cost
\(\sum_{g\le A}1/g\sum_{l\le B}1/l^2\).
For the corresponding two-term equation \(k_1x_1^2=k_2x_2^2\)
with positive coefficients the bound is \(O(AB)\).
Write \(x_1=gr,x_2=gs\) with \(r,s\) coprime and
\(k_1=ls^2,k_2=lr^2\). At \(m=\max(r,s)\) there are \(O(m)\)
pairs, at most \(A/m\) values of \(g\), and at most \(B/m^2\)
values of \(l\). The sum is \(O(AB)\).

\subsection{Two bounds for the same boxes}

In a positive dyadic box for
\[
 x_1^2y_1^3z_1+x_2^2y_2^3z_2=x_3^2y_3^3z_3
\]
write the respective scales as \(A_i,Y_i,B_i\), and let
\[
 q_i=A_iY_i,\quad Q_*=\prod_i q_i,\quad Y_*=\prod_iY_i,\quad
 H_i=A_i^2Y_i^3B_i,\quad R_*=\prod_i A_iY_iB_i .
\]
In particular \(\prod_i H_i=R_*Q_*Y_*\).
Let \(\mathcal N\) count represented primitive triples up to the
box sizes. The first bound, for any pivot \(i\) and remaining
indices \(j,k\), is
\begin{equation}\label{eq:pivot}
 \mathcal N\ll h^C\left(\frac{R_*}{H_i}
          +\sqrt{H_jH_k}\sqrt{\frac{q_i^3}{Q_*}}\right).
\end{equation}
For the proof, if \(I\) is a positive dyadic interval with
scale \(D\ge1\), one has
\begin{equation}\label{eq:char}
 \frac1{\varphi(m)}\sum_{\substack{\chi\bmod m\\\chi\ne\chi_0}}
 \left|\sum_{n\in I}\chi(n)\right|^4
 \ll \tau(m)^C(1+\log(2mD))^C D^2 .
\end{equation}
For \(m>1\) put \(I_m=\{n\in I\cap\ZZ:\gcd(n,m)=1\}\).
Extend characters by zero off the units. On expanding the fourth
power, the average of
\(\chi(x_1x_2)\overline{\chi(x_3x_4)}\) over all characters
modulo \(m\), for \(x_i\in I_m\), is the indicator of
\(x_1x_2\equiv x_3x_4\pmod m\) by orthogonality.
The principal summand is \(1\) on all of \(I_m^4\).
Thus the left side of \eqref{eq:char} is
\[
 \#\{(x_1,x_2,x_3,x_4)\in I_m^4:
             x_1x_2\equiv x_3x_4\pmod m\}
       -\frac{|I_m|^4}{\varphi(m)}.
\]
Compare Ayyad, Cochrane and Zheng
\cite[author version, p.~1, (4)]{ACZ} for a prime \(p\) and a common
interval of \(1\le B<p\) consecutive integers containing no multiple
of \(p\). For general moduli, Cochrane and Shi give the unit
identity for \(1\le B<m\) and a fourth-moment bound for all
positive integer lengths \(B\)
\cite[author version, p.~2, (5) and Theorem~1]{CS}.
We give a direct lattice proof of \eqref{eq:char}.
For each unit \(r\bmod m\), let \(C_r\) count unit pairs in
\(I^2\) with \(x\equiv ry\bmod m\), and write \(\lambda_r\) for the
first minimum of its congruence lattice with no unit condition.
For \(m>1\) invert the condition \(\gcd(y,m)=1\). In the term for
\(d\mid m\), \(d\mid y\) gives a sublattice of determinant \(md\)
and minimum at least \(\lambda_r\). The common main term for
interval length \(D'\) is \(A_m=(D')^2\varphi(m)/m^2\), and
the discrepancy is \(O(\tau(m)(1+D/\lambda_r))\) by
\eqref{eq:discrep} with the box scaled to unit size.
If \(\lambda_r\le T<m\), both coordinates of a shortest vector
are nonzero and have the same gcd \(g\) with \(m\). There are
\(O((T/g)^2)\) such pairs and at most \(g\) residues per pair after
division. Summing in \(g\mid m\) gives \(O(\tau(m) T^2)\)
residues. For \(T\ge m\) the same bound is immediate, so a dyadic
sum gives \(\sum_r\lambda_r^{-2}\ll\tau(m)\log(2m)\).
If \(D\ge\sqrt m\), the squared constant errors already total
\(O(\tau(m)^2D^2)\). If \(D<\sqrt m\), sum them only for
\(\lambda_r\ll D\), including every nonzero \(C_r\).
The rest have \(C_r=0\) and their squared main terms total
\(O(D^4/m)\). Hence the variance about \(A_m\) has the claimed
bound, and centering at the true mean only decreases it.
The character transform of \(C_r\) is
\(|\sum_{n\in I}\chi(n)|^2\). Parseval with the principal component
removed proves \eqref{eq:char}. For \(m=1\) the sum is empty.

Fix \(x_i,y_1,y_2,y_3\), and set \(m=x_i^2y_i^3\).
Both nonpivot products are units modulo \(m\) for a primitive
solution. If either \(y_j,y_k\) is a nonunit this gives no solutions.
Otherwise the congruence equates \(x_j^2z_j\) to \(x_k^2z_k\)
times a fixed unit, and \(z_i\) is then determined by the equation.
Character orthogonality gives an average of four interval factors
with exponents \(2,1,-2,-1\) on the character and a unit phase.
There are at most \(2^{\omega(m)+1}\) characters squaring to
the principal character, and at most this many preimages of any
character, by the prime-power unit groups. Also \(m/\varphi(m)\le
2^{\omega(m)}\). The exceptional contribution is
\(O(\tau(m)^C A_jB_jA_kB_k/m)\), which also covers \(m=1\).
For the others Hölder's inequality and \eqref{eq:char} give
\(O(h^C\tau(m)^C\sqrt{A_jB_jA_kB_k})\).
Sum over the fixed variables using the divisor mean bound.
The resulting factors are
\[
 \frac{A_iY_*A_jB_jA_kB_k}{A_i^2Y_i^3}=\frac{R_*}{H_i},
 \qquad
 A_iY_*\sqrt{A_jB_jA_kB_k}=\sqrt{H_jH_k q_i^3/Q_*}.
\]

The second box bound is
\begin{equation}\label{eq:cubicbox}
 \mathcal N\ll h^C(H_1H_2H_3)^{1/3}Y_*^{-1/6}
                         \prod_i(1+H_i/q_i^3)^{1/3}.
\end{equation}
We give the mean-value calculation on the above box scales.
Write \(e(\theta)=e^{2\pi i\theta}\),
\(S_0(\theta)=\sum_{x\asymp A,z\asymp B}e(\theta x^2z)\),
\(D_0=A^2B+AB^2\), and use the kernels
\[
 K_Z(\theta)=\sum_{|n|<Z}(1-|n|/Z)e(n\theta).
\]
For integer \(Z\ge1\) this is the squared geometric sum divided by
\(Z\). For \(m\le Z\le m+1\) it is a convex interpolation of
\(K_m,K_{m+1}\), with weight \((m+1)(Z-m)/Z\) on the latter.
For \(0<Z\le1\) it equals 1.
For any subset of the \(x\)'s in the box define
\(U_Z(\theta)=\sum_x(K_Z(\theta x^2)-1)\). Then \(U_Z\ge-O(A)\).
Orthogonality for its nonzero frequencies and \eqref{eq:quad}
give \(\int U_Z^3\ll h^CAZ^2\). The two-term count gives
\(\int U_Z^2\ll AZ\). Since for negative \(U_Z\) its absolute
cube is at most \(O(A)U_Z^2\),
\begin{equation}\label{eq:positive}
 \int_0^1 (U_Z)_+^3\ll h^C(AZ^2+A^2 Z).
\end{equation}
Here \(1\le Z\ll B\), so the polynomial-size convention applies.
For \(Z\le1\) the excess is zero.

The geometric \(z\)-sum is majorized by a constant times the
sum of kernels on dyadic scales \(1\le Z\ll B\).
Indeed the sum is \(O(\min(B,1/\|\theta\|))\) where
\(\|\theta\|\) is distance to an integer. Choose a dyadic
\(Z\) of order \(\min(B,1/(4\|\theta\|))\) with \(Z\|\theta\|\le1/4\)
when this minimum is at least 1. On this interval the sine quotient
gives \(K_Z(\theta)\gg Z\). Otherwise \(K_1=1\) suffices.
Summing the excesses using \eqref{eq:positive} gives
\(|S_0|\le Ch A+R_0\) with \(\|R_0\|_3^3\ll h^CD_0\).
Also \(\|S_0\|_2^2\ll AB\) by the two-term count.
Split the cubic integral below and above \(2ChA\), using the
squared norm below and \(2R_0\) above. This gives
\begin{equation}\label{eq:basecubic}
 \|S_0\|_3^3\ll h^C D_0 .
\end{equation}

For two positive integers \(y,y'\asymp Y\) put \(q=y/\gcd(y,y')\).
Average the majorant for \(|S_0(y'^3\theta)|\) over
\(\theta+j/y^3\), \(0\le j<y^3\).
A mode \(n\) for \(x\) survives precisely when \(q^3\mid x^2n\).
With \(d=\gcd(q^3,x^2)\) and \(r=q^3/d\), the averaged kernel is
\(K_{Z/r}(r y'^3x^2\theta)\).
Group \(x\)'s with a given \(d\) and write \(x=vx'\), with
\(v=\prod_{p^a\parallel d}p^{\lceil a/2\rceil}\).
Integer dilation preserves circle integrals.
An empty group or \(Z/r\le1\) has no excess.
For other groups apply \eqref{eq:positive} with the rescaled
\(A/v,Z/r\), and use \(Z\ll B\).
The cube of the excess norm is bounded by
\[
 h^C\left(\frac{A^2B}{v^2r}+\frac{AB^2}{vr^2}\right)
 \ll h^C D_0 q^{-3/2},
\]
since \(v^2r\ge q^3\) and \(vr^2\ge q^{3/2}\).
Sum the norms over \(d\mid q^3\) and the dyadic scales.
The baseline still counts each \(x\) once per scale. The average
is bounded by \(ChA+R_{y,y'}\), with
\(\|R_{y,y'}\|_3\ll h^C D_0^{1/3}\tau(q)^C q^{-1/2}\).
For a fixed \(y\), each possible \(q\mid y\) comes from at most
\(O(q)\) values of \(y'\) in the box. Hence the sum of these
norms over \(y'\) is \(O(h^C D_0^{1/3}\sqrt Y\,\tau(y)^{C+1})\),
where the exponent on \(\tau\) can be increased.

Put \(f_y(\theta)=S_0(y^3\theta)\) and \(S_*=\sum_{y\asymp Y}f_y\).
Its squared norm is \(O(h^C ABY)\): the multiplicity at \(n=x^2y^3z\)
is at most \(\tau(n)^2\), and this is at most
\(\tau(x)^4\tau(y)^6\tau(z)^2\) in the sum over representations.
Choose \(K=\sqrt Y\). On \(|S_*|\le C KAY\) the cubic cost is
\(O(h^C KA^2B Y^2)\) by the squared norm. Outside, the terms
with \(|f_y|>KA\) supply at least half of \(|S_*|\) in the
sum of absolute values for sufficiently large absolute \(C\).
Cauchy--Schwarz bounds the remaining cubic integral by
\[
 O\left(Y\sum_y\int_{\{|f_y|>KA\}} |f_y|^2|S_*|\right).
\]
The domain and the squared factor are \(1/y^3\)-periodic.
Average the last factor by the preceding estimate, summed over
\(y'\). Its baseline is \(O(hAY)\). Since
\(\int_{\{|f_y|>KA\}}|f_y|^2\le\|S_0\|_3^3/(KA)\),
the total baseline cost is \(O(h^C D_0Y^3/K)\).
For the excess, Hölder and \eqref{eq:basecubic} give a cost at most
\(O(h^C Y\sum_y D_0\sqrt Y\,\tau(y)^{C+1})
=O(h^C D_0 Y^{5/2})\).
At \(K=\sqrt Y\) all three contributions have the last order.
Apply these calculations in the three boxes and use
Hölder on the absolute product of the three sums in the
orthogonality integral. The cubic contribution for box \(i\)
has scale
\[
 (A_i^2 B_i+A_iB_i^2)Y_i^{5/2}
 =H_iY_i^{-1/2}(1+H_i/q_i^3).
\]
Multiplying cube roots proves \eqref{eq:cubicbox}.

\subsection{The exceptional count}

For \(n\ge1\) let \(q(n)^2\) be its largest square divisor and
\(m(n)=n/q(n)^2\). Put
\[
 y(n)=\prod_{\substack{p^e\parallel n\\e\ge3,\ e\ {\rm odd}}}p,
 \qquad x(n)=q(n)/y(n),\qquad z(n)=m(n)/y(n).
\]
Thus \(n=x(n)^2y(n)^3z(n)\). For an exponent \(e\), set
\(f=\lfloor e/2\rfloor\), \(b'=\one_{\{e\ge3,\ e\ {\rm odd}\}}\).
The exponents in \(x,y,z\) are \(f-b',b',\one_{e=1}\).
For the three entries use \(q=\prod q(n_i)\),
\(M_0=\prod m(n_i)\), \(Y_0=\prod y(n_i)\), where \(n_i=a,b,c\).
Pairwise coprimality makes \(M_0\) squarefree and gives
\begin{equation}\label{eq:primeids}
 abc=q^2M_0,\qquad D(abc)=q^2Y_0,\qquad
 Q(abc)=qY_0\,q/\rad q.
\end{equation}
The last two identities follow from the respective local exponents
\(2f+b'\) and \(f+b'+\max(f-1,0)\).

For fixed \(q\), each prime has three possible labels and two
possible full exponents (\(2f\) or \(2f+1\)).
For any of these at most \(6^{\omega(q)}\) marks, \(D>ab\)
implies \(AB/D=O(1)\) on a contributing dyadic \(a,b\)-box.
Thus \eqref{eq:rough} gives \(O(1)\) primitive pairs in each box.
Summation through \(q\le T\le X^{O(1)}\) gives \(O(Th^C)\).
Alternatively, for each \(M_0\), split the squarefree factors
between \(m(a),m(b),m(c)\) in at most \(3^{\omega(M_0)}\) ways.
The square-root variables in the resulting conic are primitive.
Use \eqref{eq:conic} with \(D_z=M_0,D_{z,0}=1,H_0=\sqrt X\).
Summing through \(M_0\le T\le X\) gives
\(O(h^C(T+\sqrt{XT}))\). If \(q>X\), then \(M_0<X\).
The two counts at \(T=X\) prove the unconditioned bound.

Now impose \(E\ge-h+v\) and let \(\epsilon=1/40\).
The cases \(q<Xe^{-\epsilon v}\) and \(M_0<Xe^{-2\epsilon v}\)
each cost \(O(Xh^Ce^{-\epsilon v})\), by the respective counts.
The latter includes \(q>Xe^{\epsilon v}\).
Otherwise \(abc\ge X^3e^{-4\epsilon v}\), hence
\(ab\ge X^2e^{-4\epsilon v}\) and
\(\log Q(abc)\ge h+(1-4\epsilon)v\).
If \(Y_0<e^{2v/3}\), \eqref{eq:primeids} implies
\(\log(q/\rad q)\ge(1/3-5\epsilon)v\).
The elementary bound
\[
 \sum_{q\le T}6^{\omega(q)}(q/\rad q)^{1/2}\ll Th^C
 \qquad(T\le X^{O(1)})
\]
follows by dividing by \(q\), multiplying by \(T\), and using
Euler factors with \(p^e\)-term \(6p^{-(e+1)/2}\).
The first powers cost a logarithmic factor and the rest are
summable. Use this up to \(Xe^{\epsilon v}\) with the preceding
cost per colored \(q\). The exponent of \(v\) is at most
\(\epsilon-(1/3-5\epsilon)/2=-19/240<-\epsilon\).

If \(Y_0\ge e^{2v/3}\), put the nine variables \(x(n_i),y(n_i),z(n_i)\)
in dyadic boxes. There are \(O((1+h)^9)\) boxes with \(H_i\ll X\),
\(Q_*\gg Xe^{-\epsilon v}\), \(Y_*\gg e^{2v/3}\).
If any \(q_i^3/Q_*\le e^{-2\epsilon v}\), \eqref{eq:pivot}
at that index gives the second term \(O(Xe^{-\epsilon v})\).
Its first term satisfies
\(R_*/H_i=H_jH_k/(Q_*Y_*)\ll Xe^{-(2/3-\epsilon)v}\).
Otherwise every \(H_i/q_i^3\ll e^{3\epsilon v}\), and
\eqref{eq:cubicbox} gives \(O(h^CX e^{(-1/9+3\epsilon)v})\).
Since \(1/9-3/40>1/40\), this proves Proposition~\ref{prop:leak}
with one absolute \(C_0\), uniformly including the endpoints.

\subsection{The actual rank and its marks}\label{subsec:actual}

Because \(\widehat E=E\) on \(D\le ab\), the difference of the two
tail counts at \(-u+y\) is at most the exceptional count at
\(v=h-u+y=t+y-h\). Here \(u>y\) eventually by
\eqref{eq:slack} and \(s|y|=O(1/L)\), so \(v<h\).
Use Proposition~\ref{prop:leak} for \(v\ge0\) and its coarse
bound for \(v<0\). This proves the replacement claimed in
\eqref{eq:rankcondition}. At \(u=h,\ y=\BC(h)+z\), the main
term is \(Xe^{-z}\), and \(\BC(h)\gg L\) makes the exceptional
count negligible. For \(u=h-\kappa S\), \(t=h+\kappa S\) and
\(\BC(t)=(2\sqrt6+o(1))S\) by the saddle estimates.
The logarithm of the ratio of the exceptional bound to the main
term is at most
\[
 C_0L+\left(\kappa-\frac{\kappa+2\sqrt6}{40}+o(1)\right)S+O(1),
\]
which tends to \(-\infty\) for the stated strict range of \(\kappa\).
Bracketing the counts at \(z=\pm\epsilon\) for each fixed
\(\epsilon>0\) gives the rank statements, allowing ties.

If each triple is retained independently with probability \(1/X\),
let \(M_{\rm sample}(X)\) be its largest retained score, with
empty maximum \(-\infty\). At \(b_X=-h+\BC(h)\) the strict
distribution function at \(b_X+z\) is
\((1-1/X)^{N_X(b_X+z)}\). By \eqref{eq:rankcount} this tends to
\(\exp(-e^{-z})\). The weak distribution function is between
the strict ones at \(z,z+\epsilon\) for each \(\epsilon>0\),
giving the same limit.

For fixed \(z\), choose a triple uniformly from the population
in \eqref{eq:rankcount}. For \(n_i=a,b,c\) put \(P_i^{(2)}=
\prod_{p^2\mid n_i}p\) and use \(s=s(h)\). Then
\[
 \begin{aligned}
 &\big(E-b_X-z,(s\log P_i^{(2)}-\ell)_{i=1}^3,
             s\log(X/a),s\log(X/b)\big) \\
 &\quad\Longrightarrow
     \big(Z_0,(G_i-\gamma)_{i=1}^3,\max(Z_1,Z_2),\min(Z_1,Z_2)\big),
 \end{aligned}
\]
with independent rate-one exponentials \(Z_i\) and standard Gumbels
\(G_i\), before sorting.
For the proof we use \(u=h\), \(y=\BC(h)+z\), \(t=h\) and \(s=s(h)\)
in the notation of Theorem~\ref{thm:rank}. First discard the triples
with \(D(abc)>ab\). As in the proof of \eqref{eq:rankcount}, there are
\(o(X)\) of them with \(E\ge b_X+z\), for each fixed \(z\). For every
other triple \(\widehat E=E\). Every powerful divisor of \(abc\) divides
\(D(abc)\), so for such a triple with \(E\ge b_X+z\) the largest
qualifying divisor of Section~\ref{subsec:rect} is \(D(abc)\), whose
labeled radicals are the \(P_i^{(2)}\). It therefore suffices to prove
the joint law for the triples with \(\widehat E\ge b_X+z\), with the
\(P_i^{(2)}\) replaced by the labeled radicals of the largest qualifying
divisor, which we call the selected mark.

Let \(K_1\subset\RR^3\) and \(K_2\subset\RR^2\) be products of
intervals, possibly unbounded. Count the triples with
\(\widehat E\ge b_X+z\) whose selected mark has
\((s\log\rad d_i-\ell)_{i=1}^3\in K_1\) and whose
\((s\log(X/a),s\log(X/b))\in K_2\). Run the upper count of
Section~\ref{subsec:rect} on this set. Bad selected marks and the
rectangles outside \eqref{eq:central} still contribute \(o(X)\). In a
central rectangle the good selected marks have \(J(d)\ge T-2\eta\), and
each contributes at most
\((1+o(1))\operatorname{area}\,\pi(\boldsymbol d)/\zeta(2)\) pairs. The
rectangle therefore contributes at most
\[
 (1+o(1))\frac{\operatorname{area}}{\zeta(2)}\,
 \PP_\pi\big(J\ge T-2\eta,\ (s\log\rad d_i-\ell)_{i=1}^3\in K_1\big).
\]
Here \(T-2\eta=t+v\) with \(v=y-R'-2\eta=O(\log L/s)\), since
\(sy=O(1/L)\) and by \eqref{eq:central}. By
Section~\ref{subsec:radmarks}, along every such sequence of \(v\) and
hence uniformly in the central rectangles, this probability is
\((\PP\{(G_i-\gamma)_{i=1}^3\in K_1\}+o(1))\PP_\pi(J\ge T-2\eta)\).
In a rectangle \((s\log(X/a),s\log(X/b))\) differs from
\((sr_1,sr_2)\) by at most \(s\eta\to0\). As in the proof of
\eqref{eq:witness} the weights \(\eta^2e^{-sR'}\) of the rectangles,
divided by their sum, converge in the scaled variables \(x_i=sr_i\) to
the density \(2e^{-x_1-x_2}\one_{x_1\ge x_2\ge0}\) of the sorted pair,
and the boundary of \(K_2\) has measure zero. Summing as in the proof of
\eqref{eq:witness}, the count is at most
\[
 e^{O(\eta)}(1+o(1))\,Xe^{-z}\,\PP\{(G_i-\gamma)_{i=1}^3\in K_1\}\,
 \PP\{(\max(Z_1,Z_2),\min(Z_1,Z_2))\in K_2\}+o(X).
\]
The count does not depend on \(\eta\). Letting \(\eta\downarrow0\), its
upper limit divided by \(Xe^{-z}\) is at most the product of the two
probabilities.

The complement of \(K_1\times K_2\) in \(\RR^5\) is a disjoint union of
finitely many products of intervals, and each satisfies the same upper
bound. The total number of triples with \(\widehat E\ge b_X+z\) is
\((1+o(1))Xe^{-z}\) by \eqref{eq:witness}. Subtracting the bounds for
the complement from the total, the lower limit of the count for
\(K_1\times K_2\) divided by \(Xe^{-z}\) is at least the same product.
The limit law has continuous
coordinates, so every product of intervals is a continuity set, and the
convergence of these probabilities gives the joint convergence of the
radical and height coordinates to independent \((G_i-\gamma)_{i=1}^3\)
and \((\max(Z_1,Z_2),\min(Z_1,Z_2))\).

Finally apply this at \(z+r\) for fixed \(r\ge0\), and divide by
\(N_X(b_X+z)\sim Xe^{-z}\). The proportion of the population with
\(E-b_X-z\ge r\) and the other coordinates in \(K_1\times K_2\) tends to
\(e^{-r}\PP\{(G_i-\gamma)_{i=1}^3\in K_1\}
\PP\{(\max(Z_1,Z_2),\min(Z_1,Z_2))\in K_2\}\). Since \(E-b_X-z\ge0\)
on the population, these are the probabilities for an independent
rate-one exponential \(Z_0\). This gives the independent overshoot and
the asserted joint convergence.

\section{The independent-prime maximum}

For each primitive positive pair \(a<b\), take an independent copy
\(J_{a,b}\) of the score under \(\pi\) from Section~\ref{sec:euler}.
Write \(E_{a,b}^*=J_{a,b}-\log(ab)\) and
\(M^*(X)=\max_{(a,b)\in\mathcal T_X}E_{a,b}^*\).

Robert, Stewart and Tenenbaum \cite[Conjecture~C and \S4]{RST} conjecture
an upper bound and an infinitely-often lower bound for \(c/R\) as a function
of \(R=\rad(abc)\) for coprime positive triples \(a+b=c\).
The maximum \(M^*(X)\) uses independent scores on primitive pairs with
\(a+b\le X\) and is centered at \(\BC(2h)\), where \(h=\log X\).

\begin{theorem}\label{thm:model}
For every fixed \(z\in\RR\),
\[
 \PP\{M^*(X)\le\BC(2h)+z\}\longrightarrow \exp(-e^{-z}).
\]
With one fixed independent score for each pair, almost surely
\[
 \liminf_{X\to\infty}\frac{M^*(X)-\BC(2h)}{L}=0,\qquad
 \limsup_{X\to\infty}\frac{M^*(X)-\BC(2h)}{L}=\frac12 .
\]
\end{theorem}

\begin{proof}
For \(y=O(S)\), the expected number of scores at least \(y\) is
\begin{equation}\label{eq:modeltail}
 \sum_{(a,b)\in\mathcal T_X}\PP_\pi(J\ge\log(ab)+y)
 \sim e^{\BC(2h)-y}.
\end{equation}
In each central logarithmic rectangle of Section~\ref{subsec:rect},
use the primitive pair count with density \(1/\zeta(2)\), from
the same lattice count with \(d=1\). Apply \eqref{eq:tail} at
\(T=2h-R'+y\) and at \(T-2\eta\) to bracket the sum.
It gives, up to factors \(e^{O(\eta)}(1+o(1))\),
\[
 \eta^2\frac{Z(s)e^{2hs-(1-s)y}}{\zeta(2)\sqrt{2\pi V}}
         e^{-sR'} .
\]
The arbitrary-threshold estimate handles the far rectangles as
in \eqref{eq:central}, without the \(L^2\) loss. Apply
\eqref{eq:logintegral}, \(sy=o(1)\), and then the two limits
in \(h,\eta\). This also gives the corresponding integral
asymptotic on fixed interior rectangles in scaled logarithmic
coordinates, since the same Möbius and local estimates are uniform.
At \(y=\BC(2h)+z\) the largest individual probability tends to zero,
as \(y\to\infty\) and \(J\) is almost surely finite.
Independence, expansion of the logarithm of the product of the
complementary probabilities, and \eqref{eq:modeltail} give
\(\PP(M^*(X)<\BC(2h)+z)\to\exp(-e^{-z})\).
Squeezing at \(z,z+\epsilon\) gives the weak inequality.

For the almost sure bounds, the variation of \(\BC(2h)\) as a
function of \(h\) is governed by \(2s(2h)\) plus \(O(1/h)\) in its
derivative. Indeed the stationary exponent has derivative \(s\)
in \(t\), \(ds/dt=-1/V\), and \(|\Phi'''(s)|=O(N/s^3)\)
by the third-moment estimate. Differentiating the logarithmic
normalization in \eqref{eq:B} therefore costs \(O(1/(sV))=O(1/h)\).
At \(h_n=n^2\) consecutive centerings differ by \(o(1)\).
For any \(b_1>1/2\) the expected counts above
\(\BC(2h_n)+b_1\log h_n\) are summable by \eqref{eq:modeltail}.
At \(\BC(2h_n)-\epsilon\log h_n\) with \(\epsilon>0\), the
probability of no exceedance is \(O(\exp(-c h_n^\epsilon))\)
by independence. Apply Borel--Cantelli and interpolate using
the monotonicity of \(M^*\). This gives lower limit at least zero
and upper limit at most \(1/2\), taking a countable sequence of
parameters to the endpoints.

For the matching upper limit take \(h_n=n^2\log n\) instead.
By \eqref{eq:saddle}, \(s(2h_n)(h_n-h_{n-1})\) is bounded away
from zero. In the sum at \(X_n=e^{h_n}\), use \(s=s(2h_n)\)
and take a fixed interior rectangle of scaled logarithmic
coordinates \(x_i=sr_i\) with \(0<x_2<x_1\) and \(x_1\) smaller
than a fixed positive lower bound for \(s(h_n-h_{n-1})\).
For large \(n\), \(a+b\le e^{h_n}\) there since \(x_2\) stays
positive, and \(a+b>e^{h_{n-1}}\) since already \(b>e^{h_{n-1}}\).
This rectangle carries a fixed positive fraction of the
asymptotic expected count by the restricted form of
\eqref{eq:modeltail}. For \(0<b_0<1/2\) the probability of an
exceedance in it at \(\BC(2h_n)+b_0\log h_n\) is at least
a constant times \(h_n^{-b_0}\), by independence and the
smallness of the expected count. The pair sets in these
rectangles are disjoint for distinct \(n\). Their probabilities
have divergent sum, so the second Borel--Cantelli lemma gives
upper limit at least \(b_0\), and hence at least \(1/2\).
Finally the distributional limit implies
\((M^*(X)-\BC(2h))/L\to0\) in probability. A deterministic
subsequence with summable deviation probabilities then gives
lower limit at most zero almost surely.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}